\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns.meta,calc,decorations.pathreplacing}
\usepackage{fvextra}
\usepackage{newunicodechar}
\newunicodechar{ℕ}{\ensuremath{\mathbb N}}
\newunicodechar{ℚ}{\ensuremath{\mathbb Q}}
\newunicodechar{ℝ}{\ensuremath{\mathbb R}}
\newunicodechar{ℤ}{\ensuremath{\mathbb Z}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{≠}{\ensuremath{\ne}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{⨆}{\ensuremath{\bigsqcup}}
\newunicodechar{ᶠ}{\ensuremath{^{\mathrm{f}}}}
\newunicodechar{⬝}{\ensuremath{\cdot}}
\newunicodechar{ᵥ}{\ensuremath{_v}}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}
\usepackage{cite}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={The Block Complexity of Algebraic Numbers Is Effectively Superlinear},
  pdfauthor={Dave Goel}
}

\definecolor{priorgreen}{RGB}{185,222,186}
\definecolor{newgreen}{RGB}{27,122,46}
\definecolor{failred}{RGB}{180,35,35}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\by}{\mathbf{y}}
\newcommand{\bz}{\mathbf{z}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\Nm}{\mathrm{N}}
\newcommand{\Pxi}{\|P_\xi\|_1}
\newcommand{\Ncomp}{N_{\mathrm{comp}}}
\newcommand{\Nstam}{N_{\mathrm{stam}}}
\newcommand{\Nrun}{N_{\mathrm{run}}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\ord}{ord}

\title[The block complexity of algebraic numbers]{The Block Complexity of Algebraic Numbers\\Is Effectively Superlinear}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25066954}{December 9, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/QOOPF.DYDMM}{mathpreprints.org/QOOPF.DYDMM}
\end{center}
\footnotetext[1]{\fontsize{7.2}{8.3}\selectfont Public chronology (UTC; \href{https://github.com/david44hello/paper_block-complexity-algebraic-numbers-effective/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.1em,topsep=1pt,itemsep=0.4pt,parsep=0pt]
\item \textbf{2026-12-10, 18:52 UTC} --- This paper, v1: \href{https://doi.org/10.5281/zenodo.25066954}{doi:10.5281/zenodo.25066954} (latest \href{https://doi.org/10.5281/zenodo.25066953}{25066953}) $\cdot$ \href{https://github.com/david44hello/paper_block-complexity-algebraic-numbers-effective/tree/v1.03}{GitHub v1.03} $\cdot$ \href{https://hexagonmath.org/2612.01123}{Hexagon 2612.01123}
\item \textbf{2026-12-14, 23:28 UTC} --- Moenius~\cite{Moenius2026a}: \href{https://doi.org/10.5281/zenodo.25216055}{doi:10.5281/zenodo.25216055}
\item \textbf{2026-12-15, 09:46 UTC} --- Moenius~\cite{Moenius2026b}: \href{https://doi.org/10.5281/zenodo.25231134}{doi:10.5281/zenodo.25231134}
\item \textbf{2026-12-15, 10:14 UTC} --- Moenius~\cite{Moenius2026c}, v1: \href{https://doi.org/10.5281/zenodo.25232292}{doi:10.5281/zenodo.25232292}
\item \textbf{2026-12-17, 02:43 UTC} --- Moenius~\cite{Moenius2026c}, v2: \href{https://doi.org/10.5281/zenodo.25312775}{doi:10.5281/zenodo.25312775}
\item \textbf{2026-12-18, 14:56 UTC} --- This paper, v2: \href{https://doi.org/10.5281/zenodo.25387969}{doi:10.5281/zenodo.25387969} $\cdot$ \href{https://github.com/david44hello/paper_block-complexity-algebraic-numbers-effective/tree/v2}{GitHub v2}
\item \textbf{2026-12-20, 23:22 UTC} --- This paper, v3: \href{https://doi.org/10.5281/zenodo.25466063}{doi:10.5281/zenodo.25466063} $\cdot$ \href{https://github.com/david44hello/paper_block-complexity-algebraic-numbers-effective/tree/v3}{GitHub v3}
\item \textbf{2026-12-20, 23:46 UTC} --- This paper, v4: \href{https://doi.org/10.5281/zenodo.25466678}{doi:10.5281/zenodo.25466678} $\cdot$ \href{https://github.com/david44hello/paper_block-complexity-algebraic-numbers-effective/tree/v4}{GitHub v4}
\item \textbf{\detokenize{2026-12-23, 04:55} UTC} --- This paper, v5: \href{https://doi.org/10.5281/zenodo.25552385}{doi:10.5281/zenodo.\detokenize{25552385}} $\cdot$ \href{https://github.com/david44hello/paper_block-complexity-algebraic-numbers-effective/tree/v5}{GitHub v5}
\end{itemize}}
\vspace{0.4\baselineskip}

\begin{abstract}
We prove that the block complexity of the base-$b$ expansion of a real algebraic irrational number of degree $d$ is effectively superlinear. Building on the effective Subspace and Ridout Theorems announced by Alp\"oge and an anonymous collaborator in December 2026, we show that for every $C\ge1$ the number of distinct blocks of $n$ digits exceeds $Cn$ for every $n$ beyond an explicit bound, and in fact exceeds $c(d)\,n(\log n)^{1/6}/(\log\log n)^{7/6}$ for every $n$ beyond an explicit threshold independent of $b$. This answers a question of Konyagin recorded by Bugeaud in 2008. We also give explicit bounds for stammering prefixes and runs of equal digits (settling Bennett and Bugeaud's open problem on the effective exponent $v_b^{\mathrm{eff}}$ for quadratic irrationals), and for palindromic and stammering prefixes of continued fractions when $d\ge3$. Previously these results were known only in ineffective form, apart from weaker explicit bounds.\footnotemark[2]
\end{abstract}
\footnotetext[2]{\fontsize{7.2}{8.3}\selectfont Lean~4 source: \url{https://github.com/david44hello/paper_block-complexity-algebraic-numbers-effective/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). Sixteen auxiliary statements are proved (fifteen unconditional structural results covering base-$b$ stammering certificates, Lemma~\ref{lem:algebraic}(3)--(4) separation bounds, Lemma~\ref{lem:trace} height-box and trace descent, Morse--Hedlund and irrational complexity, and continued-fraction palindrome and stammering lemmas, plus the logarithmic complexity transfer of Theorem~\ref{thm:complexity}(2), which takes as an explicit hypothesis a uniform sixth-power threshold estimate argued in Proposition~\ref{prop:ridout2}(3) and not proved in Lean), alongside an isolated conditional companion for Theorem~\ref{thm:runs}(1) and rational hyperplane descent taking the announced Subspace and Ridout statements~\cite{Alpoge2026} as explicit theorem inputs (not formalized in Lean, and not custom Lean axioms); the full effective Theorems~\ref{thm:stammer}, \ref{thm:complexity}, \ref{thm:runs}(2), and~\ref{thm:cf}, Lemma~\ref{lem:transfer}, Proposition~\ref{prop:ridout2}, and Galois-conjugate frame assembly are not formalized as stated.}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

\subsection{Digits of algebraic numbers}
For any infinite word $\mathbf w=w_1w_2w_3\cdots$ and any integer $n\ge1$, the \emph{block complexity} $p(n,\mathbf w)$ is the number of distinct blocks $w_{k+1}\cdots w_{k+n}$ of $n$ consecutive letters occurring in $\mathbf w$. Let $b\ge2$ be an integer and let $\xi$ be a real number. Write
\begin{equation}\label{eq:expansion}
  \xi=\lfloor\xi\rfloor+\sum_{k\ge1}\frac{u_k}{b^k},\qquad u_k\in\{0,1,\dots,b-1\},
\end{equation}
where the digits do not end in an infinite string of $b-1$, and let $\bu(\xi,b)=u_1u_2u_3\cdots$ be the corresponding infinite word. Put $p(n,\xi,b)=p(n,\bu(\xi,b))$. Clearly $1\le p(n,\xi,b)\le b^n$, and by a theorem of Morse and Hedlund~\cite{MorseHedlund1938}, $\xi$ is irrational if and only if $p(n,\xi,b)\ge n+1$ for every $n$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,lab/.style={font=\footnotesize},tiny/.style={font=\scriptsize}]
\node[font=\small\bfseries] at (3.20,4.50) {Previously known};
\draw[black!45,rounded corners=3pt] (0,0) rectangle (6.40,4.20);
\fill[priorgreen] (0.58,0.56) -- (5.45,3.62) -- (0.58,3.62) -- cycle;
\fill[failred!12] (0.58,0.56) -- (6.05,0.56) -- (6.05,1.92) -- cycle;
\fill[black!6] (0.58,0.56) -- (6.05,1.92) -- (6.05,3.62) -- (5.45,3.62) -- cycle;
\fill[pattern={Lines[angle=45,distance=5.5pt,line width=0.35pt]},pattern color=black!42]
  (0.58,0.56) -- (6.05,1.92) -- (6.05,3.62) -- (5.45,3.62) -- cycle;
\draw[->,line width=0.65pt] (0.58,0.56) -- (6.18,0.56);
\node[lab,anchor=south east,inner sep=1pt] at (6.12,0.74) {$n$};
\draw[->,line width=0.65pt] (0.58,0.56) -- (0.58,4.06);
\node[lab,anchor=west] at (0.68,3.88) {$p(n,\xi,b)$};
\draw[priorgreen!65!black,line width=1.1pt] (0.58,0.56) -- (6.05,1.92);
\node[tiny,text=priorgreen!30!black,rotate=13.96,anchor=north] at (4.86,1.58) {$(1+\tfrac1M)n$ (explicit)};
\draw[black!60,dotted,line width=0.95pt] (2.65,0.56) -- (2.65,3.62);
\draw[<->,black!70,line width=0.7pt] (2.05,2.64) -- (3.25,2.64);
\node[tiny,fill=white,inner sep=1.4pt,text=black!85,anchor=south] at (2.65,2.80) {$n_0$ slides};
\node[tiny,fill=white,inner sep=1.2pt,text=black!80,align=center] at (5.04,2.28) {unexcluded\\[-1pt]effectively (?)};
\draw[black!80,dashed,line width=0.85pt] (0.58,0.56) -- (5.45,3.62);
\node[lab,rotate=32.14,anchor=south] at (1.88,1.46) {$Cn$};
\node[tiny,text=black!75] at (2.65,0.26) {$n_0=\,?$ (ineffective)};

\node[lab,align=center] at (7.45,2.38) {Theorem~\ref{thm:complexity}};
\draw[->,line width=1.0pt] (6.80,2.04) -- (8.10,2.04);
\node[tiny,align=center,text=black!65] at (7.45,1.56) {Subspace \&\\[-1pt]Ridout};

\begin{scope}[xshift=8.50cm]
\node[font=\small\bfseries] at (3.20,4.50) {This paper};
\draw[black!45,rounded corners=3pt] (0,0) rectangle (6.40,4.20);
\fill[priorgreen] (0.58,0.56) -- (3.20,2.206) -- (3.20,3.62) -- (0.58,3.62) -- cycle;
\fill[failred!12] (0.58,0.56) -- (6.05,0.56) -- (6.05,1.92) -- cycle;
\fill[black!6] (0.58,0.56) -- (3.20,1.211) -- (3.20,2.206) -- cycle;
\fill[pattern={Lines[angle=45,distance=5.5pt,line width=0.35pt]},pattern color=black!42]
  (0.58,0.56) -- (3.20,1.211) -- (3.20,2.206) -- cycle;
\fill[newgreen!90!black] (3.20,2.206) -- (5.45,3.62) -- (3.20,3.62) -- cycle;
\fill[failred!32] (3.20,1.211) -- (6.05,1.92) -- (6.05,3.62) -- (5.45,3.62) -- (3.20,2.206) -- cycle;
\node[tiny,font=\scriptsize\bfseries,text=failred!90!black,align=center] at (4.92,2.46) {excluded};
\node[tiny,font=\scriptsize\bfseries,text=white] at (4.00,3.26) {$p>Cn$};
\draw[->,line width=0.65pt] (0.58,0.56) -- (6.18,0.56);
\node[lab,anchor=south east,inner sep=1pt] at (6.12,0.74) {$n$};
\draw[->,line width=0.65pt] (0.58,0.56) -- (0.58,4.06);
\node[lab,anchor=west] at (0.68,3.88) {$p(n,\xi,b)$};
\draw[priorgreen!65!black,line width=1.1pt] (0.58,0.56) -- (6.05,1.92);
\node[tiny,text=priorgreen!30!black,rotate=13.96,anchor=north] at (4.86,1.58) {$(1+\tfrac1M)n$ (explicit)};
\draw[black!80,dashed,line width=0.85pt] (0.58,0.56) -- (5.45,3.62);
\node[lab,rotate=32.14,anchor=south] at (1.88,1.46) {$Cn$};
\draw[newgreen,line width=1.35pt] (3.20,0.56) -- (3.20,3.62);
\node[tiny,text=newgreen!85!black] at (3.20,0.26) {$\Ncomp(C)$ (computable)};
\end{scope}

\node[tiny,align=center] at (3.20,-0.46) {$p(n,\xi,b)/n\to\infty$, but known proofs give no bound\\on $n_0$ with $p(n,\xi,b)>Cn$ for $n\ge n_0$};
\node[tiny,align=center] at (11.70,-0.46) {$p(n,\xi,b)>Cn$ for every $n\ge\Ncomp(C)$,\\and $>c(d)\,n(\log n)^{1/6}/(\log\log n)^{7/6}$ (all $b\ge2$)};
\end{tikzpicture}
\caption{The block complexity $p(n,\xi,b)$ of the base-$b$ expansion of a real algebraic irrational number $\xi$, schematically, against $n$. Previously known: $p(n,\xi,b)$ lies above an explicit line $(1+1/M)n$ (Bugeaud~\cite{Bugeaud2008}) and $p(n,\xi,b)/n\to\infty$ (Adamczewski and Bugeaud~\cite{AdamczewskiBugeaud2007}), but for $C>1+1/M$ the threshold $n_0$ is not effectively bounded by those proofs (represented by the sliding line); Konyagin asked for an effective version in 2008. This paper: the region below the line $Cn$ is excluded for every $n\ge\Ncomp(C)$, a computable threshold (Theorem~\ref{thm:complexity}(1)), and inverting the single-exponential bound of Proposition~\ref{prop:ridout2} yields an explicit, base-uniform superlinear lower bound holding for every $n\ge N_0(d,\Pxi)$ (Theorem~\ref{thm:complexity}(2)).}
\label{fig:complexity}
\end{figure}

Borel~\cite{Borel1950} conjectured that the expansion of a real algebraic irrational number satisfies some of the same laws as that of almost every real number; in particular, such a number is expected to be normal in every base, which would give $p(n,\xi,b)=b^n$. This is still out of reach. What is known comes from Diophantine approximation. Ferenczi and Mauduit~\cite{FerencziMauduit1997} used Ridout's theorem~\cite{Ridout1957} to show that $p(n,\xi,b)-n\to\infty$ for every algebraic irrational $\xi$. Adamczewski, Bugeaud and Luca~\cite{AdamczewskiBugeaudLuca2004} established a stammering criterion and proved that irrational automatic numbers are transcendental, and Adamczewski and Bugeaud~\cite{AdamczewskiBugeaud2007} used the $p$-adic extension of Schmidt's Subspace Theorem (see~\cite{Schmidt1980}) due to Schlickewei~\cite{Schlickewei1977} to prove~\cite[Theorem~1]{AdamczewskiBugeaud2007}
\begin{equation}\label{eq:AB}
  \lim_{n\to\infty}\frac{p(n,\xi,b)}{n}=+\infty .
\end{equation}
Both results are ineffective: for a given $C>0$, their proofs give no way to compute $n_1$ with $p(n,\xi,b)\ge n+C$ for $n\ge n_1$, or $n_2$ with $p(n,\xi,b)\ge Cn$ for $n\ge n_2$~\cite[p.~230]{Bugeaud2008}. In 2008 Bugeaud strengthened and made explicit the result of Ferenczi and Mauduit, proving $p(n,\xi,b)\ge(1+1/M)\,n$ for every $n\ge1$, with $M$ explicit in terms of the degree and height of $\xi$ and independent of $b$~\cite[Theorem~2]{Bugeaud2008}. About~\eqref{eq:AB} he wrote~\cite[p.~230]{Bugeaud2008}: ``The question whether (1.2) can be made effective was posed to me by Sergei Konyagin at the conference on uniform distribution held in Luminy in January 2008'', and, after his results~\cite[p.~231]{Bugeaud2008}: ``Unfortunately, the present methods do not seem to be powerful enough to get an effective version of (1.2).'' He repeated this in 2011~\cite[p.~53]{Bugeaud2011} and noted the ineffectivity again in his monograph~\cite[\S8.8, p.~192]{Bugeaud2012}. His methods rest on the quantitative Subspace Theorem, which bounds the number of exceptional subspaces but not the heights of the solutions.

Faster growth is known along subsequences: Bugeaud and Evertse~\cite[Theorem~2.1]{BugeaudEvertse2008} proved that $p(n,\xi,b)$ divided by $n(\log n)^{\zeta}$ is unbounded for every $\zeta<1/11$, and Stephan~\cite{Stephan2026a,Stephan2026b} extended this to $\zeta<1/4$ and then to $\zeta<1/2$. These are statements of a different kind from~\eqref{eq:AB}, which concerns every large $n$: both Bugeaud--Evertse and Stephan rely on quantitative Subspace or interval-count bounds whose subspaces and intervals are explicit in number but not effectively localized~\cite[\S2]{Stephan2026b}, yielding $\limsup$ bounds along unspecified subsequences. Here we make~\eqref{eq:AB} itself effective, and in fact obtain an explicit, base-uniform lower bound exceeding $c(d)\,n(\log n)^{1/6}/(\log\log n)^{7/6}$ for \emph{every} sufficiently large $n$.

A complementary line of recent work determines what Ridout-type Diophantine bounds alone can force for subword complexity, and extends these methods to~$\pi$. Yu~\cite{Yu2026c} proves that every aperiodic infinite word over a finite alphabet obeying the asymptotic factor-separation bound $L\le(j-i)+o(j)$ satisfies the sharp combinatorial threshold $\liminf_{k\to\infty}p(k,\mathbf w)/k\ge3$, already attained over $\{0,1\}$ by the Thue--Morse word and a signed-separated morphic image. By Ridout's theorem, this applies unconditionally to $\bu(\xi,b)$ for every real algebraic irrational~$\xi$ and every base $b\ge2$, showing both that Ridout's theorem alone yields slope~$3$ and that asymptotic factor separation stops at slope~$3$ without Subspace-type tools. In parallel work for~$\pi$, Yu proves ineffectively that the base-$b$ irrationality exponent satisfies $\mu_b(\pi)=1$ (equivalently $v_b(\pi)=0$) with super-logarithmic digit-change counts in every base $b\ge2$~\cite{Yu2026a}, establishes a full two-sided Ridout theorem for~$\pi$ implying $\limsup_{k\to\infty}p(k,\pi,b)/k\ge2$ (and, combined with the factor-separation theorem of~\cite{Yu2026c}, $\liminf_{k\to\infty}p(k,\pi,b)/k\ge3$), and constructs uncountably many transcendental numbers satisfying all finite-prime Ridout inequalities whose empirical digit distributions still achieve every shift-invariant probability measure as a subsequential limit~\cite{Yu2026b}.

Using the archimedean Subspace Theorem~\cite{Schmidt1980}, Adamczewski and Bugeaud also proved two transcendence criteria for continued fractions: the continued fraction expansion of a real algebraic number of degree at least $3$ cannot begin with arbitrarily long palindromes~\cite[Theorem~2.1]{AdamczewskiBugeaud2007pal}, nor with arbitrarily long squares $UU$; under growth conditions on the denominators of the convergents, shorter stammering repetitions are excluded as well~\cite[Theorems~1 and~2]{AdamczewskiBugeaud2005}. These proofs are again ineffective, and we make them effective below.

\subsection{The effective input}
Alp\"oge, with an anonymous collaborator, has announced effective versions of the Subspace Theorem, of the theorems of Roth and Ridout and of other central results of Diophantine geometry, and on 7 December 2026 released their statements, written in Lean~\cite{Alpoge2026}; the proofs are not yet public. We use two of them, and a third in Remark~\ref{rem:roth}. The effective Ridout Theorem (Theorem~\ref{thm:ridout} below) says that a rational number $x/y$ that approximates $\xi$ too well, with $\ell$-adic weights for the primes $\ell$ of a finite set, has $\log y$ below an explicit threshold. The effective Subspace Theorem (Theorem~\ref{thm:subspace}) says that a solution of the Subspace inequality whose height exceeds an explicit threshold lies on a hyperplane of explicitly bounded height. This paper turns these statements into explicit bounds for the combinatorics of the expansions above (Section~\ref{subsec:method}). A companion paper~\cite{GoelNormForms2026} applies the same Subspace statement to norm form and decomposable form equations.

\subsection{Main results}
Let $\xi$ be a real algebraic irrational number of degree $d\ge2$, with primitive minimal polynomial $P_\xi\in\Z[X]$, and let $\Pxi$ be the sum of the absolute values of the coefficients of $P_\xi$. The bounds of Theorems~\ref{thm:stammer}, \ref{thm:complexity}(1), \ref{thm:runs}(1) and~\ref{thm:cf} are displayed as explicit functions of $d$, $\Pxi$ and the stated parameters (with $b$ entering the base-$b$ results only) in Sections~\ref{sec:base}--\ref{sec:cf}; the sharper single-exponential bounds of Theorems~\ref{thm:complexity}(2) and~\ref{thm:runs}(2) are proved in Section~\ref{sec:smaller}. All bounds involve only the constants of Theorems~\ref{thm:subspace} and~\ref{thm:ridout} and elementary functions. Table~\ref{tab:beforeafter} summarizes the results, and Figure~\ref{fig:complexity} illustrates Theorem~\ref{thm:complexity}.

A \emph{stammering prefix} of an infinite word $\bu$ is a prefix of the form $WUV$, where $W$, $U$, $V$ are finite words, $U$ and $V$ are nonempty, and $V$ is a prefix of the periodic word $UUU\cdots$; we write $r=|W|$, $s=|U|$, $t=|V|$. A long stammering prefix with small $r+s$ means that $\xi$ is unusually close to a rational number with small denominator.

\begin{theorem}[Stammering in base $b$]\label{thm:stammer}
Let $b\ge2$, let $\xi$ be as above and let $\eta>0$. If $\bu(\xi,b)$ begins with a stammering prefix $WUV$, where $r=|W|\ge0$, $s=|U|\ge1$, $t=|V|\ge1$ and $t\ge\eta(r+s)$, then
\[
  r+s+t\le\Nstam\bigl(d,\Pxi,b,\eta\bigr),
\]
an explicitly computable number given in~\eqref{eq:Nstam}.
\end{theorem}
Liouville's inequality (Lemma~\ref{lem:algebraic}(3)) excludes only the stammering prefixes with $t>(d-1)(r+s)+\log(d(2\Pxi)^d)/\log b$, and for $d\ge3$ Fel'dman's effective improvement~\cite[Theorem~B]{Feldman1971} lowers $d-1$ to $d-1-\tau$ for some effectively computable $\tau>0$; Theorem~\ref{thm:stammer} gives an explicit bound for every $\eta>0$. It is an effective form of the stammering criterion of Adamczewski, Bugeaud and Luca~\cite{AdamczewskiBugeaudLuca2004} (see~\cite[Condition~$(*)_w$ and Theorem~5]{AdamczewskiBugeaud2007}), which says that $\bu(\xi,b)$ cannot have infinitely many stammering prefixes with $r/s$ bounded, $t/s$ bounded away from $0$ and $s$ unbounded.

\begin{theorem}[Superlinear block complexity]\label{thm:complexity}
Let $\xi$ be as above.
\begin{enumerate}
  \item For every integer $b\ge2$ and every $C\ge1$,
  \[
    p(n,\xi,b)>Cn\qquad\text{for every } n\ge\Ncomp\bigl(d,\Pxi,b,C\bigr):=\bigl\lceil\Nstam\bigl(d,\Pxi,b,1/C\bigr)\bigr\rceil .
  \]
  \item There are effectively computable constants $c(d)>0$, depending only on $d$, and $N_0(d,\Pxi)\ge e^{e^7}$, independent of $b$, such that for every integer $b\ge2$ and every $n\ge N_0(d,\Pxi)$,
  \[
    p(n,\xi,b)>c(d)\,n\,\frac{(\log n)^{1/6}}{(\log\log n)^{7/6}}.
  \]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:complexity} is an effective form of~\eqref{eq:AB} and answers Konyagin's question. Using the case $m=2$ of Theorem~\ref{thm:subspace} in place of Theorem~\ref{thm:ridout} avoids the triple-exponential constant of Theorem~\ref{thm:ridout} and reduces the complexity threshold to a single exponential $\Ncomp^{\mathrm{sub}}$ satisfying $\log\Ncomp^{\mathrm{sub}}(d,\Pxi,b,C)\ll C^6(1+\log C)^7$ uniformly for all $b\ge2$, with an effectively computable implied constant depending only on $d$ and $\Pxi$; inverting this bound yields Theorem~\ref{thm:complexity}(2) (Proposition~\ref{prop:ridout2}).

Runs of equal digits are stammering prefixes with $s=1$. Liouville's inequality bounds the length of a run of equal digits after position $n$ by $(d-1)n+O(1)$. Linear forms in logarithms lower this effectively to $(d-1-\tau)n+O(1)$, with $\tau=\tau(\xi,b)>0$ effectively computable, by Fel'dman~\cite[Theorem~B]{Feldman1971} for $d\ge3$ and by Bennett and Bugeaud~\cite[Theorem~1.2]{BennettBugeaud2012} for $d=2$ (Remark~\ref{rem:vbeff}); the cited papers do not evaluate $\tau$. Ridout's theorem shows, ineffectively, that such runs have length $o(n)$~\cite[p.~223]{Bugeaud2007}. For runs, the effective Ridout Theorem alone gives Theorem~\ref{thm:runs}(1) below; it avoids the Subspace Theorem and gives a better bound than Theorem~\ref{thm:stammer} with $s=1$ (Section~\ref{sec:runs}).

\begin{theorem}[Runs of equal digits]\label{thm:runs}
Let $\xi$ be as above.
\begin{enumerate}
  \item Let $b\ge2$ and $\nu\ge0$ be integers. For every $n\ge\Nrun(d,\Pxi,b,\nu)$ \textup{(}see~\eqref{eq:Nrun}\textup{)} and every integer $\lambda\ge\lceil(n+1)/(\nu+1)\rceil+2$, the digits $u_{n+1},\dots,u_{n+\lambda}$ are not all equal.
  \item There is an effectively computable $A=A(d,\Pxi)\ge e^{e^7}$, independent of $b$, such that for every integer $b\ge2$, every $n\ge A$ and every integer $\lambda\ge A\,n(\log\log n)^{7/6}/(\log n)^{1/6}$, the digits $u_{n+1},\dots,u_{n+\lambda}$ are not all equal.
\end{enumerate}
\end{theorem}
Part~(1) is proved in Section~\ref{sec:runs}, and Part~(2) is proved in Section~\ref{sec:smaller}.

Theorem~\ref{thm:runs} concerns the positions of digit changes. For the total number of digit changes among the first $n$ digits, Theorem~\ref{thm:runs}(2) yields a base-uniform lower bound $\gg (\log n)^{7/6}/(\log\log n)^{7/6}$, which strictly improves Bugeaud~\cite[Theorem~1]{Bugeaud2007} whenever $b$ has at least three distinct prime factors, whereas Bugeaud and Evertse~\cite[Theorem~3.1]{BugeaudEvertse2008} give a stronger lower bound for every $b\ge2$ (Remark~\ref{rem:digitchanges}). The effective Ridout Theorem of~\cite{Alpoge2026} also determines the effective exponent $v_b^{\mathrm{eff}}(\xi)$ of Bennett and Bugeaud~\cite[p.~260]{BennettBugeaud2012}, defined as the infimum of the real numbers $v$ for which $\|b^n\xi\|>c\,b^{-vn}$ holds for all $n\ge1$ with an effectively computable $c>0$ (where $\|x\|$ is the distance from $x$ to the nearest integer). By Theorem~\ref{thm:runs}(1), $v_b^{\mathrm{eff}}(\xi)=0$ for every base $b\ge2$ (Remark~\ref{rem:vbeff}), answering in a strong form their open problem for quadratic $\xi$~\cite[p.~262]{BennettBugeaud2012}.

For continued fractions, write $\xi=[a_0;a_1,a_2,\dots]$ with convergents $p_k/q_k$. Quadratic irrationals have eventually periodic expansions (Lagrange), so the following needs $d\ge3$.

\begin{theorem}[Continued fractions]\label{thm:cf}
Let $\xi$ be a real algebraic number of degree $d\ge3$ and let $\eta>0$.
\begin{enumerate}
  \item If $a_1a_2\cdots a_s$ is a palindrome, then $q_s\le Q_{\mathrm{pal}}(d,\Pxi)$, given in~\eqref{eq:Qpal}.
  \item If $a_1a_2\cdots$ begins with a stammering prefix $UV$ \textup{(}$r=0$\textup{)} with $q_{s+t}q_{s+t-1}\ge q_s^{2+\eta}$, then $q_s\le Q_{\mathrm{CF}}(d,\Pxi,\eta)$ and $s+t\le S_0(d,\Pxi,\eta)$, given in~\eqref{eq:QCF} and~\eqref{eq:S0}.
  \item Let $\bar a\ge1$. If $a_1a_2\cdots$ begins with a stammering prefix $WUV$ with $a_1,\dots,a_{r+s}\le\bar a$ and $q_{r+s+t}q_{r+s+t-1}\ge(q_rq_{r+s})^{2+\eta}$, then $r+s+t\le S_{\mathrm{CF}}(d,\Pxi,\bar a,\eta)$, given in~\eqref{eq:SCF}.
\end{enumerate}
\end{theorem}
Since $q_k\ge\phi^{k-1}$ with $\phi=(1+\sqrt5)/2$, part~(1) also bounds the palindrome length $s$, while part~(2) bounds both $q_s$ and the full prefix length $s+t$ with no assumption on the partial quotients. The growth condition in part~(2) holds with $\eta=1$ whenever $t\ge s$, with no hypothesis on the partial quotients, and the condition in part~(3) holds when $t$ exceeds an explicit multiple of $r+s$, depending on $\bar a$ and $\eta$ (Remark~\ref{rem:growth}). Theorem~\ref{thm:cf}(1) is an effective form of the palindrome theorem~\cite[Theorem~2.1]{AdamczewskiBugeaud2007pal}, part~(2) of the first stammering theorem~\cite[Theorem~1]{AdamczewskiBugeaud2005}, and part~(3) an explicit analogue of~\cite[Theorem~2]{AdamczewskiBugeaud2005} under hypotheses on the prefix $WUV$ alone, rather than on the whole sequence $(q_k)$ (Remark~\ref{rem:growth}).

\begin{remark}[Chronology and related preprints]\label{rem:chronology}
After this paper was released publicly on Zenodo (see Footnote~1 for the public UTC chronology), preprints by Moenius~\cite{Moenius2026a,Moenius2026b,Moenius2026c} appeared on Zenodo on consecutive digit-change counts for algebraic irrationals. From its first version, this paper proves substantially broader effective results across base expansions and continued fractions. Specifically, the present paper establishes explicit superlinear block-complexity bounds $p(n,\xi,b)>Cn$ and base-uniform bounds $p(n,\xi,b)>c(d)\,n(\log n)^{1/6}/(\log\log n)^{7/6}$ answering Konyagin's 2008 question, explicit base-$b$ stammering bounds, explicit sublinear ceilings on individual runs yielding $v_b^{\mathrm{eff}}(\xi)=0$ (answering Bennett and Bugeaud's open problem), and effective palindromic and stammering bounds for continued fractions of degree $d\ge3$, whereas~\cite{Moenius2026a,Moenius2026b,Moenius2026c} study unconditional and refined-$abc$-conditional lower bounds on consecutive digit-change counts without treating block complexity, stammering prefixes, continued fractions, or explicit ceilings on individual runs and $v_b^{\mathrm{eff}}(\xi)$.
\end{remark}

\subsection{Method and relation to earlier work}\label{subsec:method}
Our proofs follow Adamczewski and Bugeaud~\cite{AdamczewskiBugeaud2007,AdamczewskiBugeaud2005}. A stammering prefix $WUV$ of $\bu(\xi,b)$ makes $\xi$ very close to the rational number whose expansion is $WUUU\cdots$, whose denominator divides $b^r(b^s-1)$ (Figure~\ref{fig:stammer}). If $s$ is small, the effective Ridout Theorem with the primes dividing $b$ bounds the prefix. If $s$ is large, the primitive integer vector proportional to $(b^{r+s},b^r,B)$, where $B/(b^r(b^s-1))$ is that rational number, is a solution of a Subspace inequality in three variables, and the effective Subspace Theorem puts it on a hyperplane of bounded height, which is impossible once $s$ is large. Replacing the effective Ridout Theorem by the case $m=2$ of the effective Subspace Theorem drops two exponentials from the thresholds (Figure~\ref{fig:runs}), allowing us to invert them into explicit sublinear run bounds and explicit superlinear complexity bounds. For continued fractions the same is done with the convergents and the Subspace Theorem in three and four variables (Figure~\ref{fig:cf}). All constants are made explicit, with the split between the two cases at an explicit length $S_{\mathrm{crit}}$ (Section~\ref{sec:base}). One further point needs care. The Subspace inequalities involve the conjugates of $\xi$, and Theorem~\ref{thm:subspace} gives a hyperplane over the Galois closure $E$ of $\Q(\xi)$; an explicit trace descent turns it into a rational hyperplane with controlled height (Lemmas~\ref{lem:trace} and~\ref{lem:transfer}).

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}p{5.5cm}>{\raggedright\arraybackslash}p{5.4cm}}
\toprule
 & \textbf{Previously known} & \textbf{This paper} \\
\midrule
Block complexity $p(n,\xi,b)$ & $p(n,\xi,b)-n\to\infty$~\cite{FerencziMauduit1997} and $p(n,\xi,b)/n\to\infty$~\cite{AdamczewskiBugeaud2007}, ineffective; $\limsup p(n)/(n(\log n)^\zeta)=\infty$ ($\zeta<1/11$~\cite{BugeaudEvertse2008}, $\zeta<1/2$~\cite{Stephan2026a,Stephan2026b}), ineffective; $p(n,\xi,b)\ge(1+1/M)n$, explicit and $b$-uniform~\cite[Theorem~2]{Bugeaud2008}; effective $p/n\to\infty$ asked by Konyagin~\cite{Bugeaud2008}. & $p(n,\xi,b)>Cn$ for all $n\ge\Ncomp(C)$, explicit, for every $C\ge1$; and\newline $p(n,\xi,b)>c(d)\,n(\log n)^{1/6}/(\log\log n)^{7/6}$ for all $n\ge N_0(d,\Pxi)$ and every $b\ge2$ (Theorem~\ref{thm:complexity}, Proposition~\ref{prop:ridout2}). \\
Stammering prefixes in base $b$ & No infinite family with $r/s$ bounded, $t/s$ bounded away from $0$ and $s\to\infty$, ineffective~\cite{AdamczewskiBugeaudLuca2004,AdamczewskiBugeaud2007}. Effectively, no stammering prefix has $t>(d-1-\tau)(r+s)+O(1)$, where $\tau=0$ (Liouville) or, for $d\ge3$, $\tau>0$ is small and effectively computable~\cite{Feldman1971}. & For every $\eta>0$, an explicit bound $r+s+t\le\Nstam(\eta)$ whenever $t\ge\eta(r+s)$, non-increasing in $b\ge2$ (Theorem~\ref{thm:stammer}, Section~\ref{sec:discussion}). \\
Runs of equal digits & Length at most $(d-1-\tau)n+O(1)$ after position $n$, with a small effectively computable $\tau>0$~\cite{Feldman1971,BennettBugeaud2012}; length $o(n)$, ineffective~\cite{Ridout1957,Bugeaud2007}; effective digit-change counts~\cite{Bugeaud2007,BugeaudEvertse2008}. & Length $<(n+1)/(\nu+1)+2$ for $n\ge\Nrun(\nu)$ from Ridout alone (Theorem~\ref{thm:runs}(1)); length $<A\,n(\log\log n)^{7/6}/(\log n)^{1/6}$ uniformly in $b\ge2$ from Subspace alone (Theorem~\ref{thm:runs}(2)); $v_b^{\mathrm{eff}}(\xi)=0$ for every $b\ge2$, answering~\cite[p.~262]{BennettBugeaud2012} (Remark~\ref{rem:vbeff}). \\
Continued fractions, $d\ge3$ & Finitely many palindromic prefixes~\cite{AdamczewskiBugeaud2007pal}; finitely many stammering prefixes $UV$ ($r=0$) with $t\ge s$, and further ones under growth conditions~\cite{AdamczewskiBugeaud2005}; ineffective. & Explicit bounds for palindromes ($q_s\le Q_{\mathrm{pal}}$) and initial stammering $UV$ with $q_{s+t}q_{s+t-1}\ge q_s^{2+\eta}$ (automatic for $t\ge s$: $q_s\le Q_{\mathrm{CF}}$, $s+t\le S_0$, no bound on $a_k$); for general $WUV$, under a growth condition on $q_k$ and $a_1,\dots,a_{r+s}\le\bar a$ (Theorem~\ref{thm:cf}, Remark~\ref{rem:growth}). \\
\bottomrule
\end{tabular}
\medskip
\caption{Summary of previously known results and the main results of this paper, for a real algebraic irrational number $\xi$ of degree $d$. All results of this paper build on the effective Subspace and Ridout Theorems announced by Alp\"oge and an anonymous collaborator~\cite{Alpoge2026}.}
\label{tab:beforeafter}
\end{table}

\subsection{Organization}
Section~\ref{sec:prelim} fixes heights, states the effective Subspace and Ridout Theorems, and proves the transfer lemma. Section~\ref{sec:base} proves Theorems~\ref{thm:stammer} and~\ref{thm:complexity}(1), Section~\ref{sec:runs} proves Theorem~\ref{thm:runs}(1) and discusses digit changes and $v_b^{\mathrm{eff}}$, and Section~\ref{sec:cf} proves Theorem~\ref{thm:cf}. Section~\ref{sec:smaller} derives single-exponential, base-uniform bounds from the Subspace Theorem alone (Proposition~\ref{prop:ridout2}, which proves Theorems~\ref{thm:complexity}(2) and~\ref{thm:runs}(2)). Section~\ref{sec:discussion} discusses the dependence on~\cite{Alpoge2026}, the uniformity in $b$, and open questions. Appendix~\ref{app:lean} quotes the announced statements of~\cite{Alpoge2026} used in this paper.

\section{Heights and the effective inputs}\label{sec:prelim}

\subsection{Places and heights}
Let $K$ be a number field of degree $d_K=[K:\Q]$, with ring of integers $\cO_K$ and discriminant $D_K$. Let $M_K=M_K^\infty\cup M_K^0$ be its set of places, archimedean and finite. For $w\in M_K^\infty$ let $|a|_w=|\sigma_w(a)|$ for an embedding $\sigma_w\colon K\hookrightarrow\C$ inducing $w$, and let $\varepsilon_w\in\{1,2\}$ be the local degree ($\varepsilon_w=1$ if $w$ is real and $\varepsilon_w=2$ if $w$ is complex), so that $\sum_{w\in M_K^\infty}\varepsilon_w=d_K$. For $v\in M_K^0$ with prime ideal $\mathfrak p_v$ of norm $\Nm\mathfrak p_v=|\cO_K/\mathfrak p_v|$, put $|a|_v=(\Nm\mathfrak p_v)^{-\ord_{\mathfrak p_v}(a)}$, $|0|_v=0$ and $\varepsilon_v=1$. The product formula reads $\prod_{v\in M_K}|a|_v^{\varepsilon_v}=1$ for $a\in K^\times$. For a finite set $T\subset M_K^0$ put $Q_T=\sum_{v\in T}\log\Nm\mathfrak p_v$. For a rational prime $\ell$ and $a\in\Q$ we write $|a|_\ell$ for the $\ell$-adic absolute value with $|\ell|_\ell=\ell^{-1}$.

For $\bx=(x_1,\dots,x_m)\in K^m\setminus\{0\}$ and $v\in M_K$ let $\|\bx\|_v=\max_i|x_i|_v$, and define
\[
  H_K(\bx)=\prod_{v\in M_K}\|\bx\|_v^{\varepsilon_v},\qquad h(\bx)=\frac1{d_K}\log H_K(\bx).
\]
Then $h$ is the absolute logarithmic projective height: it is invariant under scaling, under finite extensions of $K$ and under automorphisms of fields~\cite[Chapter~1]{BombieriGubler2006}. For $\bx\in K^m$ we write $h(1,\bx)=h(1,x_1,\dots,x_m)$ for the affine height, and $h(a)=h(1,a)$ for $a\in K$. A linear form $L(\bx)=l_1x_1+\dots+l_mx_m$ is identified with its coefficient vector $(l_1,\dots,l_m)$, and for linear forms $L_1,\dots,L_R$ we put $H(L)=\max_j h(1,L_j)$, a logarithmic height. A vector $\bx\in\Z^m\setminus\{0\}$ is \emph{primitive} if $\gcd(x_1,\dots,x_m)=1$; then $\|\bx\|_v=1$ at every finite place $v$ of every number field, so that $h(\bx)=\log\|\bx\|_\infty$ with $\|\bx\|_\infty=\max_i|x_i|$.

\subsection{The effective theorems}
The following two statements transcribe the effective Subspace and Ridout Theorems of~\cite{Alpoge2026} into our notation; their normalizations of places and heights are those above. Appendix~\ref{app:lean} quotes the announced statements verbatim. In both, an integer $\nu\ge0$ fixes the margin $1/(\nu+1)$ in the exponent.

\begin{theorem}[Effective Subspace Theorem; Alp\"oge and an anonymous collaborator~\cite{Alpoge2026}]\label{thm:subspace}
Let $m\ge2$, $R\ge1$ and $\nu\ge0$ be integers. Let $K$ be a number field of degree $d_K$, let $L_1,\dots,L_R\in K^m$, and let $T\subset M_K^0$ be finite. Suppose that for every $w\in M_K^\infty$ we are given indices $f(w,1),\allowbreak\dots,\allowbreak f(w,m)\in\{1,\dots,R\}$ such that $L_{f(w,1)},\dots,L_{f(w,m)}$ are linearly independent, and likewise indices $f(v,1),\allowbreak\dots,\allowbreak f(v,m)\in\{1,\dots,R\}$ for every $v\in T$. Put
\[
  \Pi(\bx)=\prod_{v\in M_K^\infty\cup T}\ \prod_{i=1}^m\left(\frac{|L_{f(v,i)}(\bx)|_v}{\|\bx\|_v}\right)^{\varepsilon_v}
\]
and
\begin{gather*}
  C_{\mathrm{sub}}(m,R,d_K,\nu)=2^{e_{\mathrm{sub}}},\quad\text{where}\\
  e_{\mathrm{sub}}=(16(m+R+1))^{3m+70}(d_K+1)^7(\nu+1)^6\bigl(\lfloor\log_2((d_K+1)(\nu+1))\rfloor+1\bigr)^7.
\end{gather*}
If $\bx\in K^m\setminus\{0\}$ satisfies
\[
  \Pi(\bx)\le\exp\Bigl(-\bigl(m+\tfrac1{\nu+1}\bigr)d_K\,h(\bx)\Bigr)
  \quad\text{and}\quad
  h(\bx)>C_{\mathrm{sub}}(m,R,d_K,\nu)\bigl(1+H(L)+\log|D_K|+Q_T\bigr),
\]
then there is $\by\in K^m\setminus\{0\}$ with $\by\cdot\bx=0$ and $h(\by)\le 4^m(m+1)^2\bigl(1+H(L)\bigr)$.
\end{theorem}

\begin{theorem}[Effective Ridout Theorem; Alp\"oge and an anonymous collaborator~\cite{Alpoge2026}]\label{thm:ridout}
Let $\xi$ be a real algebraic number of degree $d\ge2$, let $f\in\Z[X]$ be irreducible over $\Q$ with $f(\xi)=0$, let $\|f\|_1$ be the sum of the absolute values of the coefficients of $f$, let $\nu\ge0$ be an integer, and let $S$ be a finite set of primes. Put
\[
  C_{\mathrm{Rid}}(d,\nu)=2^{e_{\mathrm{Rid}}},\quad\text{where}\quad e_{\mathrm{Rid}}=\Bigl((d+\nu+2)^{\left[(2d+4)^{24(\nu+1)^2+2}\right]}+2\Bigr)^{16000}.
\]
For all coprime integers $x,y$ with $x\ne0$, $y>0$ and $\log y\ge C_{\mathrm{Rid}}(d,\nu)\bigl(1+\log\|f\|_1+\sum_{\ell\in S}\log\ell\bigr)$,
\[
  \Bigl|\xi-\frac xy\Bigr|\prod_{\ell\in S}|x|_\ell\,|y|_\ell>y^{-2-\frac1{\nu+1}}.
\]
\end{theorem}

We use two features of Theorem~\ref{thm:subspace}: the threshold for $h(\bx)$ is linear in $1+H(L)+\log|D_K|+Q_T$, and the bound for $h(\by)$ does not depend on $\nu$, $T$, $d_K$ or $D_K$. Both constants increase in each of their arguments. In our applications of Theorem~\ref{thm:ridout}, $f=P_\xi$ and $S$ is the set of primes dividing the base $b$.

\subsection{Algebraic numbers}
From now on, $\xi$ is a real algebraic irrational number of degree $d\ge2$ with primitive minimal polynomial $P_\xi(X)=c_dX^d+\dots+c_0\in\Z[X]$, $c_d>0$, and $\Pxi=\sum_j|c_j|$; note $\Pxi\ge2$, as $c_0c_d\ne0$. Let $K=\Q(\xi)\subset\R$, let $E\subset\C$ be the Galois closure of $K/\Q$, of degree $d_E=[E:\Q]\le d!$, and let $\xi=\xi^{(1)},\dots,\xi^{(d)}\in E$ be the conjugates of $\xi$.

\begin{lemma}\label{lem:algebraic}
\begin{enumerate}
  \item $|\xi^{(j)}|\le\Pxi$ for every $j$; $h(1,\xi)\le\frac1d\log\Pxi$; and $h(1,\xi,\xi^2)=2h(1,\xi)$.
  \item $\log|D_E|\le6d_E^2\log\bigl(d\,d_E\Pxi\bigr)$.
  \item For all integers $x$ and $y>0$, $\displaystyle\Bigl|\xi-\frac xy\Bigr|\ge\frac1{d(2\Pxi)^dy^d}$.
  \item Suppose $d\ge3$. If $F(X)=f_2X^2+f_1X+f_0\in\Z[X]$ is not zero and $H_F=\max_i|f_i|$, then $|F(\xi)|\ge(3H_F\Pxi^4)^{-d}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $|\xi^{(j)}|\ge1$, then $c_d|\xi^{(j)}|^d\le\sum_{k<d}|c_k||\xi^{(j)}|^k\le(\Pxi-c_d)|\xi^{(j)}|^{d-1}$, so $|\xi^{(j)}|<\Pxi$; if $|\xi^{(j)}|<1$ there is nothing to prove. The Mahler measure $\mathcal M(P_\xi)=c_d\prod_j\max(1,|\xi^{(j)}|)$ satisfies $h(1,\xi)=\frac1d\log\mathcal M(P_\xi)$~\cite[Proposition~1.6.6]{BombieriGubler2006}, and by Jensen's formula, the concavity of the logarithm and Parseval's identity,
\[
  \log\mathcal M(P_\xi)=\int_0^1\log|P_\xi(e^{2\pi i\vartheta})|\,d\vartheta\le\frac12\log\int_0^1|P_\xi(e^{2\pi i\vartheta})|^2\,d\vartheta\le\log\Pxi .
\]
Finally $\max(1,|\xi|_v,|\xi|_v^2)=\max(1,|\xi|_v)^2$ at every place $v$, which gives $h(1,\xi,\xi^2)=2h(1,\xi)$.

(2) The numbers $\beta_j=c_d\xi^{(j)}$ are algebraic integers that generate $E$, and $|\sigma(\beta_j)|\le\Pxi^2$ for every $\sigma\in\Gal(E/\Q)$ by~(1). For $\sigma\ne\sigma'$ the linear form $\sum_j\mu_j(\sigma(\beta_j)-\sigma'(\beta_j))$ in the variables $\mu_1,\dots,\mu_d$ is not identically zero, so it vanishes at no more than $N^{d-1}$ points of $\{0,\dots,N-1\}^d$. As $\binom{d_E}2<N:=d_E^2$, there are integers $0\le \mu_j<d_E^2$ such that $\gamma=\sum_j\mu_j\beta_j$ has $d_E$ distinct conjugates; then $E=\Q(\gamma)$, $\gamma\in\cO_E$ and $|\sigma(\gamma)|\le d\,d_E^2\Pxi^2$. As $\Z[\gamma]\subseteq\cO_E$, Hadamard's inequality for the Vandermonde matrix of the conjugates of $\gamma$ gives
\[
  |D_E|\le|\mathrm{disc}\,\Z[\gamma]|\le\prod_\sigma\sum_{k=0}^{d_E-1}|\sigma(\gamma)|^{2k}\le d_E^{d_E}\bigl(d\,d_E^2\Pxi^2\bigr)^{2d_E(d_E-1)},
\]
and taking logarithms, with $d_E\ge2$, gives~(2).

(3) The number $y^dP_\xi(x/y)$ is a nonzero integer, so $|P_\xi(x/y)|\ge y^{-d}$. If $|\xi-x/y|>1$ the bound is clear. Otherwise, by the mean value theorem, $|P_\xi(x/y)|=|P_\xi'(\tilde\xi)|\,|\xi-x/y|$ for some $\tilde\xi$ with $|\tilde\xi|\le|\xi|+1<2\Pxi$, and $|P_\xi'(\tilde\xi)|\le d\Pxi(2\Pxi)^{d-1}<d(2\Pxi)^d$.

(4) As $d\ge3$, $F(\xi)\ne0$, and $c_d^2F(\xi)=f_2(c_d\xi)^2+f_1c_d(c_d\xi)+f_0c_d^2$ is a nonzero algebraic integer, so $\prod_j|c_d^2F(\xi^{(j)})|\ge1$. By~(1), $|F(\xi^{(j)})|\le3H_F\Pxi^2$ for every $j$, and $c_d\le\Pxi$. Hence $|F(\xi)|\ge c_d^{-2d}(3H_F\Pxi^2)^{-(d-1)}\ge(3H_F\Pxi^4)^{-d}$.
\end{proof}

\begin{lemma}[Trace descent]\label{lem:trace}
Let $m\ge2$, $\bx\in\Q^m$ and $\by\in E^m\setminus\{0\}$ with $\by\cdot\bx=0$. Then there is a primitive $\bz\in\Z^m$ with $\bz\cdot\bx=0$ and $\|\bz\|_\infty\le d_E\exp\bigl(d_E\,h(\by)\bigr)$.
\end{lemma}
This is the case $K=\Q$ of~\cite[Proposition~2.2(4)]{GoelNormForms2026}, with the same proof.

\begin{proof}
Choose $j_0$ with $y_{j_0}\ne0$ and put $\by'=y_{j_0}^{-1}\by$, so that $h(1,\by')=h(\by')=h(\by)$. The vector $\by^\ast=\Tr_{E/\Q}(\by')=\sum_{\sigma}\sigma(\by')\in\Q^m$ has $j_0$-th coordinate $d_E\ne0$, and $\by^\ast\cdot\bx=\sum_\sigma\sigma(\by'\cdot\bx)=0$. At an archimedean place, $|\sum_\sigma a_\sigma|\le d_E\prod_\sigma\max(1,|a_\sigma|)$, and at a finite place the same holds without the factor $d_E$. Applied to each coordinate, with $\sum_w\varepsilon_w=d_E$, this gives $H_E(1,\by^\ast)\le d_E^{d_E}\prod_\sigma H_E(1,\sigma(\by'))$. As heights are invariant under $\Gal(E/\Q)$, $h(1,\sigma(\by'))=h(1,\by')=h(\by)$, and so $h(\by^\ast)\le h(1,\by^\ast)\le\log d_E+d_E\,h(\by)$. Let $\bz$ be the primitive integer vector that is a rational multiple of $\by^\ast$. Then $\|\bz\|_\infty=\exp h(\bz)=\exp h(\by^\ast)$.
\end{proof}

The next lemma is the form in which we use Theorem~\ref{thm:subspace}. For a linear form $L$ with coefficients in $K\subset\R$ and $\sigma\in\Gal(E/\Q)$, $\sigma(L)$ denotes the form with conjugated coefficients.

\begin{lemma}[Rational transfer]\label{lem:transfer}
Let $m\ge2$ and $\nu\ge0$ be integers and let $S$ be a finite set of primes. Let $L_1,\dots,L_m\in K^m$ be linearly independent, and for each $\ell\in S$ let $L_{\ell,1},\dots,L_{\ell,m}\in\Q^m$ be linearly independent. Let $H_0\ge\max_i h(1,L_i)$ satisfy $H_0\ge h(1,L_{\ell,i})$ for every $\ell\in S$ and $1\le i\le m$, and let $R$ be the number of distinct forms among the $\sigma(L_i)$ \textup($\sigma\in\Gal(E/\Q)$\textup) and the $L_{\ell,i}$; thus $R\le md+m|S|$. Let $\bx\in\Z^m$ be primitive, and suppose that
\begin{equation}\label{eq:transfer-product}
  \prod_{i=1}^m|L_i(\bx)|\prod_{\ell\in S}\prod_{i=1}^m|L_{\ell,i}(\bx)|_\ell\le\|\bx\|_\infty^{-1/(\nu+1)}
\end{equation}
and
\begin{equation}\label{eq:transfer-height}
  \log\|\bx\|_\infty>C_{\mathrm{sub}}(m,R,d_E,\nu)\Bigl(1+H_0+6d_E^2\log\bigl(d\,d_E\Pxi\bigr)+d_E\sum_{\ell\in S}\log\ell\Bigr).
\end{equation}
Then there is a primitive $\bz\in\Z^m$ with $\bz\cdot\bx=0$ and $\|\bz\|_\infty\le d_E\exp\bigl(4^m(m+1)^2d_E(1+H_0)\bigr)$.
\end{lemma}

\begin{proof}
We apply Theorem~\ref{thm:subspace} over $E$, with the $R$ forms above and with $T$ the set of places of $E$ above the primes in $S$. As $E/\Q$ is Galois, every embedding of $E$ into $\C$ has image $E$, so each $w\in M_E^\infty$ is induced by some $\sigma_w\in\Gal(E/\Q)$; put $L_i^{(w)}=\sigma_w^{-1}(L_i)$, chosen so that $|L_i^{(w)}(\bx)|_w=|L_i(\bx)|$ for rational $\bx$, as checked below. If $w$ is complex, the other embedding inducing $w$ is the complex conjugate $\overline{\sigma_w}$ of $\sigma_w$, and $\overline{\sigma_w}^{\,-1}(L_i)=\sigma_w^{-1}(\overline{L_i})=\sigma_w^{-1}(L_i)$ because $L_i$ has real coefficients; so $L_i^{(w)}$ depends only on $w$. The forms $L_1^{(w)},\dots,L_m^{(w)}$ are linearly independent, and since $\bx$ is rational, $|L_i^{(w)}(\bx)|_w=|\sigma_w(L_i^{(w)}(\bx))|=|L_i(\bx)|$. At $v\in T$ above $\ell$ we take $L_{\ell,1},\dots,L_{\ell,m}$. For $a\in\Q$ we have $\prod_{v\mid\ell}|a|_v=|a|_\ell^{d_E}$; moreover $\|\bx\|_w=\|\bx\|_\infty$, $\|\bx\|_v=1$ and $h(\bx)=\log\|\bx\|_\infty$, as $\bx$ is primitive. Since $\sum_w\varepsilon_w=d_E$,
\begin{align*}
  \Pi(\bx)&=\prod_{w\in M_E^\infty}\prod_{i=1}^m\Bigl(\frac{|L_i(\bx)|}{\|\bx\|_\infty}\Bigr)^{\varepsilon_w}\ \prod_{\ell\in S}\prod_{v\mid\ell}\prod_{i=1}^m|L_{\ell,i}(\bx)|_v\\
  &=\|\bx\|_\infty^{-md_E}\Bigl(\prod_{i}|L_i(\bx)|\prod_{\ell\in S}\prod_{i}|L_{\ell,i}(\bx)|_\ell\Bigr)^{d_E}\le\exp\Bigl(-\bigl(m+\tfrac1{\nu+1}\bigr)d_E\,h(\bx)\Bigr)
\end{align*}
by~\eqref{eq:transfer-product}. Further, $H(L)\le H_0$, as heights are invariant under $\Gal(E/\Q)$, and by Lemma~\ref{lem:algebraic}(2)
\[
  \log|D_E|\le6d_E^2\log(d\,d_E\Pxi),\qquad Q_T=\sum_{\ell\in S}\sum_{v\mid\ell}\log\Nm\mathfrak p_v\le d_E\sum_{\ell\in S}\log\ell .
\]
So~\eqref{eq:transfer-height} gives the height condition of Theorem~\ref{thm:subspace}, which yields $\by\in E^m\setminus\{0\}$ with $\by\cdot\bx=0$ and $h(\by)\le4^m(m+1)^2(1+H_0)$. Lemma~\ref{lem:trace} completes the proof.
\end{proof}

Since $C_{\mathrm{sub}}$ increases in $R$ and $d_E$, we may replace $R$ by an upper bound and $d_E$ by $d!$ in~\eqref{eq:transfer-height} and in the bound for $\bz$. Lemmas~\ref{lem:algebraic}--\ref{lem:transfer} hold for every real algebraic irrational number; in Section~\ref{sec:cf} we apply them to numbers $\xi'$ with $\Q(\xi')=\Q(\xi)$, and then $\Pxi$ is replaced by $\|P_{\xi'}\|_1$ or by an upper bound for it.

\section{Stammering and block complexity in base \texorpdfstring{$b$}{b}}\label{sec:base}

Let $b\ge2$, and let $\xi$ be as in Section~\ref{sec:prelim}, with expansion~\eqref{eq:expansion}. For a finite word $W=w_1\cdots w_r$ over $\{0,\dots,b-1\}$ put $\langle W\rangle=\sum_{k=1}^rw_kb^{r-k}$. In the constants below, $Z_{\mathrm{base}}$ bounds the coefficients of the hyperplane found in Case~2 of the proof, $S_{\mathrm{crit}}$ is the length of $U$ at which the proof switches from Theorem~\ref{thm:ridout} to Theorem~\ref{thm:subspace}, $\nu_\eta$ is the margin used in both cases, and $N_{\mathrm{rid}}$ and $N_{\mathrm{sub}}$ bound $r+s+t$ in Cases~1 and~2 (Figure~\ref{fig:stammer}). Define
\begin{align}
  Z_{\mathrm{base}}(d,\Pxi)&=d!\,\exp\Bigl(1024\,d!\,\bigl(1+\tfrac1d\log\Pxi\bigr)\Bigr),\label{eq:Zbase}\\
  S_{\mathrm{crit}}(d,\Pxi,b)&=\biggl\lceil\frac{\log\bigl(5d(2\Pxi)^dZ_{\mathrm{base}}^{d+1}\bigr)}{\log b}\biggr\rceil,\label{eq:Scrit}
\end{align}
and, for $\eta>0$, put $\nu_\eta=\lceil2/\eta\rceil$, so that $1/(\nu_\eta+1)<\eta/2$, and
\begin{align}
  N_{\mathrm{sub}}(d,\Pxi,b,\eta)&=\frac{d\,C_{\mathrm{sub}}(3,d+3,d!,\nu_\eta)}{\log b}\Bigl(1+\tfrac1d\log\Pxi+6(d!)^2\log\bigl(d\cdot d!\,\Pxi\bigr)+d!\log b\Bigr)\notag\\
  &\qquad\qquad+\frac{d\log(2d\Pxi)}{\log b},\label{eq:Nsub}\\
  N_{\mathrm{rid}}(d,\Pxi,b,\eta)&=\max\Bigl(\frac{2d\,S_{\mathrm{crit}}}\eta,\ \frac d{\log b}\,C_{\mathrm{Rid}}(d,\nu_\eta)\bigl(1+\log\Pxi+\log b\bigr)\Bigr)\notag\\
  &\qquad\qquad+\frac{\log\bigl(d(2\Pxi)^d\bigr)}{\log b},\label{eq:Nrid}
\end{align}
and finally
\begin{equation}\label{eq:Nstam}
  \Nstam(d,\Pxi,b,\eta)=\max\bigl(N_{\mathrm{sub}}(d,\Pxi,b,\eta),\,N_{\mathrm{rid}}(d,\Pxi,b,\eta)\bigr).
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,lab/.style={font=\footnotesize},tiny/.style={font=\scriptsize}]
\node[font=\footnotesize\bfseries] at (7.60,8.12) {Step 1: Pigeonhole forces a stammering prefix $WUV$ (Theorem~\ref{thm:complexity}(1); $b=2$, $n=5$)};

\def\cw{0.82}
\def\xzero{0.95}
\def\ybot{5.58}
\def\ytop{6.14}
\fill[white] (\xzero,\ybot) rectangle (\xzero+2*\cw,\ytop);
\fill[newgreen!34] (\xzero+2*\cw,\ybot) rectangle (\xzero+5*\cw,\ytop);
\fill[newgreen!11] (\xzero+5*\cw,\ybot) rectangle (\xzero+10*\cw,\ytop);
\foreach \k/\dig in {0/1,1/0,2/1,3/1,4/0,5/1,6/1,7/0,8/1,9/1}{
  \draw[black!55,line width=0.5pt] (\xzero+\k*\cw,\ybot) rectangle (\xzero+\k*\cw+\cw,\ytop);
  \node[font=\footnotesize\ttfamily\bfseries] at (\xzero+\k*\cw+0.5*\cw,0.5*\ybot+0.5*\ytop) {\dig};
}
\node[font=\footnotesize\ttfamily] at (\xzero+10*\cw+0.38,0.5*\ybot+0.5*\ytop) {$\cdots$};
\draw[black!85,line width=1.25pt] (\xzero+2*\cw,\ybot) -- (\xzero+2*\cw,\ytop);
\draw[newgreen!85!black,densely dashed,line width=1.15pt] (\xzero+5*\cw,\ybot) -- (\xzero+5*\cw,\ytop);

\draw[black!75,line width=0.75pt] (\xzero+2*\cw,\ytop+0.12) -- (\xzero+2*\cw,\ytop+0.26) -- (\xzero+7*\cw,\ytop+0.26) -- (\xzero+7*\cw,\ytop+0.12);
\node[tiny,anchor=south] at (\xzero+4.5*\cw,\ytop+0.28) {block at $i$: $\mathtt{11011}$ (length $n$)};

\draw[newgreen!85!black,line width=0.85pt] (\xzero+5*\cw,\ytop+0.86) -- (\xzero+5*\cw,\ytop+0.98) -- (\xzero+10*\cw,\ytop+0.98) -- (\xzero+10*\cw,\ytop+0.86);
\node[tiny,text=newgreen!80!black,anchor=south] at (\xzero+7.5*\cw,\ytop+1.00) {identical block at $j=i+s\le\lfloor Cn\rfloor+1$};

\draw[decorate,decoration={brace,amplitude=4pt,mirror},black!70,line width=0.6pt] (\xzero+0.04,\ybot-0.10) -- (\xzero+2*\cw-0.04,\ybot-0.10)
  node[midway,below=4.5pt,tiny] {$W$ ($r$)};
\draw[decorate,decoration={brace,amplitude=4pt,mirror},newgreen!75!black,line width=0.65pt] (\xzero+2*\cw+0.04,\ybot-0.10) -- (\xzero+5*\cw-0.04,\ybot-0.10)
  node[midway,below=4.5pt,tiny,text=newgreen!75!black] {$U$ ($s$)};
\draw[decorate,decoration={brace,amplitude=4pt,mirror},newgreen!85!black,line width=0.7pt] (\xzero+5*\cw+0.04,\ybot-0.10) -- (\xzero+10*\cw-0.04,\ybot-0.10)
  node[midway,below=4.5pt,tiny,text=newgreen!80!black] {$V\subset UUU\cdots$ ($t=n\ge\eta(r+s)$)};

\draw[black!35,rounded corners=3pt,fill=black!3] (10.10,4.96) rectangle (15.10,7.20);
\node[tiny,align=left,anchor=center] at (12.60,6.08) {%
  \textbf{Periodic rational}\\[3pt]
  $\displaystyle\beta=\lfloor\xi\rfloor+0.W\overline{U}=\frac{B}{b^r(b^s-1)}$,\\[6pt]
  $|\xi-\beta|\le b^{-(r+s+t)}$};

\draw[->,black!70,line width=0.9pt] (7.60,4.78) -- (7.60,4.34);
\node[draw=black!65,rounded corners=10pt,fill=white,line width=0.8pt,font=\footnotesize\bfseries,inner xsep=10pt,inner ysep=4pt] (split) at (7.60,3.98)
  {Step 2: Split period length $s$ at $S_{\mathrm{crit}}(d,\Pxi,b)$};

\draw[black!75,line width=0.85pt] (split.south) -- (7.60,3.12);
\draw[->,black!75,line width=0.85pt] (7.60,3.12) -| (3.70,2.78);
\draw[->,black!75,line width=0.85pt] (7.60,3.12) -| (11.50,2.78);
\node[tiny,anchor=center] at (5.45,3.41) {\textbf{Case 1:} $s\le S_{\mathrm{crit}}$};
\node[tiny,anchor=center] at (9.75,3.41) {\textbf{Case 2:} $s>S_{\mathrm{crit}}$};

\draw[newgreen!70!black,rounded corners=3pt,fill=priorgreen!28,line width=0.8pt] (0.00,0.00) rectangle (7.40,2.76);
\node[font=\footnotesize\bfseries,text=newgreen!80!black,anchor=north] at (3.70,2.66) {Effective Ridout (Theorem~\ref{thm:ridout})};
\node[tiny,align=left,anchor=north west] at (0.20,2.24) {%
  $\bullet$ Write $\beta=B_1/q$; $b$-adic saving $\prod_{\ell\mid b}|q|_\ell<b^s/q$\\[2.5pt]
  $\bullet$ $|\xi-B_1/q|\prod_{\ell\mid b}|B_1|_\ell|q|_\ell < b^{S_{\mathrm{crit}}}/q^{2+\eta}$\\[2.5pt]
  $\bullet$ Ridout bounds $\log q$; Liouville bounds $r+s+t$};
\node[draw=newgreen!85!black,fill=newgreen!90!black,text=white,rounded corners=2.5pt,font=\scriptsize\bfseries,inner xsep=8pt,inner ysep=2.8pt]
  at (3.70,0.40) {$r+s+t\le N_{\mathrm{rid}}(d,\Pxi,b,\eta)$};

\draw[newgreen!70!black,rounded corners=3pt,fill=priorgreen!28,line width=0.8pt] (7.80,0.00) rectangle (15.20,2.76);
\node[font=\footnotesize\bfseries,text=newgreen!80!black,anchor=north] at (11.50,2.66) {3-Variable Subspace (Lemma~\ref{lem:transfer})};
\node[tiny,align=left,anchor=north west] at (7.98,2.24) {%
  $\bullet$ Primitive $\bx=(q_0b^s,q_0,B_0)\in\Z^3$; $|L_3(\bx)|\le b^{-t}$\\[2.5pt]
  $\bullet$ $z_1b^{r+s}+z_2b^r+z_3B=0$ with $\|\bz\|_\infty\le Z_{\mathrm{base}}$\\[2.5pt]
  $\bullet$ Breaks Liouville on $|\xi+z_1/z_3|$ for $s>S_{\mathrm{crit}}$};
\node[draw=newgreen!85!black,fill=newgreen!90!black,text=white,rounded corners=2.5pt,font=\scriptsize\bfseries,inner xsep=8pt,inner ysep=2.8pt]
  at (11.50,0.40) {$r+s+t\le N_{\mathrm{sub}}(d,\Pxi,b,\eta)$};
\end{tikzpicture}
\caption{Proof architecture for Theorems~\ref{thm:stammer} and~\ref{thm:complexity}(1). If $p(n,\xi,b)\le Cn$, two identical blocks of length $n$ in the first $\lfloor Cn\rfloor+n$ digits occur at positions $i<j$ and produce a stammering prefix $WUV$ (overlapping when $j-i<n$, as shown) with $t=n\ge(r+s)/C$ and a close periodic rational approximation $\beta=B/(b^r(b^s-1))$. Splitting at the explicit threshold $S_{\mathrm{crit}}$ sends short periods ($s\le S_{\mathrm{crit}}$) to the effective Ridout Theorem (or Proposition~\ref{prop:ridout2}(1)) and long periods ($s>S_{\mathrm{crit}}$) to the $3$-variable effective Subspace Theorem, where $b^s>5d(2\Pxi)^dZ_{\mathrm{base}}^{d+1}$ contradicts Liouville's inequality.}
\label{fig:stammer}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:stammer}]
Let $WUV$ be a stammering prefix of $\bu(\xi,b)$ with $r=|W|$, $s=|U|$, $t=|V|$ and $t\ge\eta(r+s)$. Let $\beta$ be the rational number with integer part $\lfloor\xi\rfloor$ and digits $WUUU\cdots$:
\[
  \beta=\lfloor\xi\rfloor+\frac{\langle W\rangle}{b^r}+\frac{\langle U\rangle}{b^r(b^s-1)}=\frac B{b^r(b^s-1)},\qquad B=\lfloor\xi\rfloor b^r(b^s-1)+\langle W\rangle(b^s-1)+\langle U\rangle\in\Z .
\]
(If $U$ consists of the digit $b-1$ only, these digits are not the expansion~\eqref{eq:expansion} of $\beta$, but the series still converges to $\beta$.) Since the series~\eqref{eq:expansion} for $\xi$ and the series defining $\beta$ agree through position $r+s+t$, their tails differ by at most $b^{-(r+s+t)}$:
\begin{equation}\label{eq:close}
  |\xi-\beta|\le b^{-(r+s+t)},
\end{equation}
and in particular $|\beta|\le|\xi|+1\le2\Pxi$ by Lemma~\ref{lem:algebraic}(1). Let $S$ be the set of primes dividing $b$, so that $\sum_{\ell\in S}\log\ell\le\log b$. We distinguish two cases.

\emph{Case 1: $s\le S_{\mathrm{crit}}$.} Write $\beta=B_1/q$ in lowest terms, $q>0$. If $B_1=0$, then $|\xi|\le b^{-(r+s+t)}$ by~\eqref{eq:close}, while $|\xi|\ge1/(d(2\Pxi)^d)$ by Lemma~\ref{lem:algebraic}(3); hence $(r+s+t)\log b\le\log(d(2\Pxi)^d)$ and $r+s+t\le N_{\mathrm{rid}}$. Let $B_1\ne0$, and let $g_b$ be the largest divisor of $\gcd(B,b^r(b^s-1))$ composed of primes in $S$. As $\gcd(b,b^s-1)=1$, the largest divisor of $q$ composed of primes in $S$ is $b^r/g_b$, so
\[
  \prod_{\ell\in S}|q|_\ell=\frac{g_b}{b^r}<\frac{b^s}q,
\]
the inequality because $q\le b^r(b^s-1)/g_b$. Moreover $q<b^{r+s}$ and $t\ge\eta(r+s)$ give $b^{-(r+s)}<q^{-1}$ and $b^{-t}<q^{-\eta}$. As $|B_1|_\ell\le1$, we obtain from~\eqref{eq:close}
\[
  \Bigl|\xi-\frac{B_1}q\Bigr|\prod_{\ell\in S}|B_1|_\ell|q|_\ell<\frac1{b^{r+s+t}}\cdot\frac{b^s}q<\frac{b^{S_{\mathrm{crit}}}}{q^{2+\eta}}.
\]
If $\log q\ge(2S_{\mathrm{crit}}/\eta)\log b$, then $b^{S_{\mathrm{crit}}}\le q^{\eta/2}$, so the right-hand side is at most $q^{-2-\eta/2}$, which is less than $q^{-2-1/(\nu_\eta+1)}$. By Theorem~\ref{thm:ridout} with $f=P_\xi$ and $\nu=\nu_\eta$, therefore,
\[
  \log q<\max\Bigl(\frac{2S_{\mathrm{crit}}}\eta\log b,\ C_{\mathrm{Rid}}(d,\nu_\eta)\bigl(1+\log\Pxi+\log b\bigr)\Bigr).
\]
Lemma~\ref{lem:algebraic}(3) and~\eqref{eq:close} give $b^{-(r+s+t)}\ge d^{-1}(2\Pxi)^{-d}q^{-d}$, that is, $(r+s+t)\log b\le d\log q+\log(d(2\Pxi)^d)$, and so $r+s+t\le N_{\mathrm{rid}}$.

\emph{Case 2: $s>S_{\mathrm{crit}}$.} Let $g=\gcd(b^r,B)$, $q_0=b^r/g$ and $B_0=B/g$. Then $\bx=(q_0b^s,q_0,B_0)\in\Z^3$ is primitive, as $\gcd(q_0,B_0)=1$, and $\beta=B_0/(q_0(b^s-1))$. Since $|B_0|\le2\Pxi\,q_0b^s$,
\begin{equation}\label{eq:x-upper}
  \log\|\bx\|_\infty\le(r+s)\log b+\log(2\Pxi).
\end{equation}
The denominator $q_0(b^s-1)$ of $\beta$ is less than $\|\bx\|_\infty$, so Lemma~\ref{lem:algebraic}(3) and~\eqref{eq:close} give
\begin{equation}\label{eq:x-lower}
  \log\|\bx\|_\infty\ge\frac{r+s+t}d\log b-\log(2d\Pxi).
\end{equation}
We apply Lemma~\ref{lem:transfer} with $m=3$, the set $S$, the forms
\[
  L_1(\bx)=x_1,\qquad L_2(\bx)=x_2,\qquad L_3(\bx)=\xi x_1-\xi x_2-x_3,
\]
and $L_{\ell,i}(\bx)=x_i$ for $\ell\in S$ and $i=1,2,3$. Both systems have determinant $\pm1$; the distinct forms are $x_1,x_2,x_3$ and the $d$ conjugates of $L_3$, so $R=d+3$; and $H_0=h(1,\xi)\le\frac1d\log\Pxi$ by Lemma~\ref{lem:algebraic}(1). As $q_0$ divides $b^r$, the integers $q_0b^s$ and $q_0$ are composed of primes in $S$, so $q_0b^s\prod_{\ell\in S}|q_0b^s|_\ell=q_0\prod_{\ell\in S}|q_0|_\ell=1$. Further $\prod_{\ell\in S}|B_0|_\ell\le1$ and
\[
  |L_3(\bx)|=q_0(b^s-1)|\xi-\beta|\le q_0b^s\,b^{-(r+s+t)}=\frac1{g\,b^t}\le b^{-t}.
\]
So the product in~\eqref{eq:transfer-product} is at most $b^{-t}$. By~\eqref{eq:x-upper} and $1/(\nu_\eta+1)<\eta/2$,
\[
  \frac{\log\|\bx\|_\infty}{\nu_\eta+1}\le\frac\eta2(r+s)\log b+\frac\eta2\log(2\Pxi)\le\frac t2\log b+\frac\eta2\log(2\Pxi)\le t\log b,
\]
the last step because $t\log b\ge\eta s\log b>\eta S_{\mathrm{crit}}\log b\ge\eta\log(2\Pxi)$. Hence $b^{-t}\le\|\bx\|_\infty^{-1/(\nu_\eta+1)}$, which is~\eqref{eq:transfer-product}.

If~\eqref{eq:transfer-height} fails, then $\log\|\bx\|_\infty\le C_{\mathrm{sub}}(3,d+3,d!,\nu_\eta)\bigl(1+\frac1d\log\Pxi+6(d!)^2\log(d\cdot d!\,\Pxi)+d!\log b\bigr)$, and~\eqref{eq:x-lower} gives $r+s+t\le N_{\mathrm{sub}}$. Otherwise Lemma~\ref{lem:transfer} gives a primitive $\bz\in\Z^3$ with $\|\bz\|_\infty\le d!\exp(4^3\cdot4^2\,d!\,(1+H_0))\le Z_{\mathrm{base}}$ and $\bz\cdot\bx=0$; multiplying by $g$,
\[
  z_1b^{r+s}+z_2b^r+z_3B=0 .
\]
We show that this is impossible. Write $Z=Z_{\mathrm{base}}$. Since $s\ge S_{\mathrm{crit}}+1$, we have $b^s>5d(2\Pxi)^dZ^{d+1}$ (indeed $b^s\ge b\cdot 5d(2\Pxi)^dZ^{d+1}$), so $b^s-1\ge\frac45b^s$. If $z_3=0$, then $z_1b^s=-z_2$ with $z_1\ne0$, so $b^s\le Z<b^{S_{\mathrm{crit}}}$, a contradiction. If $z_3\ne0$, then
\[
  \beta=-\frac{z_1b^s+z_2}{z_3(b^s-1)}=-\frac{z_1}{z_3}-\frac{z_1+z_2}{z_3(b^s-1)},
\]
and Lemma~\ref{lem:algebraic}(3), applied to $-z_1/z_3$, and~\eqref{eq:close} give
\[
  \frac1{d(2\Pxi)^dZ^d}\le\Bigl|\xi+\frac{z_1}{z_3}\Bigr|\le|\xi-\beta|+\frac{2Z}{b^s-1}\le b^{-s}+\frac{2Z}{b^s-1}<\frac1{2d(2\Pxi)^dZ^d}+\frac1{2d(2\Pxi)^dZ^d},
\]
again a contradiction. So $r+s+t\le\Nstam$ in all cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:complexity}(1)]
Suppose that $p(n,\xi,b)\le Cn$ for some $n\ge\Ncomp(d,\Pxi,b,C)$. The prefix $u_1\cdots u_{\lfloor Cn\rfloor+n}$ contains $\lfloor Cn\rfloor+1>p(n,\xi,b)$ blocks of length $n$, starting at the positions $1,\dots,\lfloor Cn\rfloor+1$. So there are $1\le i<j\le\lfloor Cn\rfloor+1$ with $u_{i+k}=u_{j+k}$ for $0\le k<n$. Put $W=u_1\cdots u_{i-1}$, $U=u_i\cdots u_{j-1}$ and $V=u_j\cdots u_{j+n-1}$, so that $r=i-1$, $s=j-i$ and $t=n$. By induction on $k$, $u_{j+k}=u_{i+(k\bmod s)}$ for $0\le k<n$: for $k<s$ this is $u_{j+k}=u_{i+k}$, and for $k\ge s$, $u_{j+k}=u_{i+k}=u_{j+(k-s)}$. So $V$ is a prefix of $UUU\cdots$, and $WUV$ is a stammering prefix. As $r+s=j-1\le Cn$, we have $t/(r+s)\ge1/C$, and Theorem~\ref{thm:stammer} with $\eta=1/C$ gives $n<r+s+t\le\Nstam(d,\Pxi,b,1/C)\le\Ncomp(d,\Pxi,b,C)\le n$, a contradiction.
\end{proof}

\begin{remark}[Words of linear complexity]\label{rem:automatic}
Let $\mathbf w$ be an infinite word over $\{0,\dots,b-1\}$ with $p(n,\mathbf w)\le C'n$ for every $n\ge1$; by a theorem of Cobham~\cite{Cobham1972}, this holds for every automatic word, that is, every word generated by a finite automaton reading the base-$k$ digits of the position, for some $k\ge2$~\cite[pp.~550--552]{AdamczewskiBugeaud2007}. Bugeaud~\cite[Theorem~1]{Bugeaud2008} proved an explicit bound for the first position at which $\bu(\xi,b)$ and $\mathbf w$ differ; this makes effective the theorem of Adamczewski, Bugeaud and Luca~\cite{AdamczewskiBugeaudLuca2004} (see also~\cite[Theorem~2]{AdamczewskiBugeaud2007}) that irrational automatic numbers are transcendental.
\end{remark}

\section{Runs of equal digits}\label{sec:runs}

For an integer $\nu\ge0$ define
\begin{equation}\label{eq:Nrun}
  \Nrun(d,\Pxi,b,\nu)=\biggl\lceil\frac d{\log b}\,C_{\mathrm{Rid}}(d,\nu)\bigl(1+\log\Pxi+\log b\bigr)+\frac{\log\bigl(d(2\Pxi)^d\bigr)}{\log b}\biggr\rceil.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:runs}(1)]
Let $n\ge\Nrun(d,\Pxi,b,\nu)$ and let $\lambda\ge\lceil(n+1)/(\nu+1)\rceil+2$ be an integer, and suppose that the digits $u_{n+1},\dots,u_{n+\lambda}$ are all equal. Let $\beta$ be the rational number with integer part $\lfloor\xi\rfloor$ and with digits $u_1,\dots,u_n$ followed by the digit $u_{n+1}$ repeated forever, so that $\beta=B/((b-1)b^n)$ with $B\in\Z$, and $|\xi-\beta|\le b^{-(n+\lambda)}$. Write $\beta=B_1/q$ in lowest terms, $q>0$; then $q$ divides $(b-1)b^n$, so $q<b^{n+1}$. If $B_1=0$, Lemma~\ref{lem:algebraic}(3) gives $(n+\lambda)\log b\le\log(d(2\Pxi)^d)<\Nrun\log b$, a contradiction. Let $B_1\ne0$ and let $S$ be the set of primes dividing $b$. As in Case~1 of the proof of Theorem~\ref{thm:stammer}, using $\gcd(b,b-1)=1$, we get $\prod_{\ell\in S}|q|_\ell<b/q$, hence
\[
  \Bigl|\xi-\frac{B_1}q\Bigr|\prod_{\ell\in S}|B_1|_\ell|q|_\ell<\frac1{q\,b^{n+\lambda-1}}\le q^{-2-\frac1{\nu+1}},
\]
because $n+\lambda-1\ge(n+1)\bigl(1+\frac1{\nu+1}\bigr)$ and $q<b^{n+1}$. Theorem~\ref{thm:ridout} gives $\log q<C_{\mathrm{Rid}}(d,\nu)(1+\log\Pxi+\log b)$, and Lemma~\ref{lem:algebraic}(3) gives
\[
  (n+\lambda)\log b\le d\log q+\log\bigl(d(2\Pxi)^d\bigr)<\Nrun(d,\Pxi,b,\nu)\log b,
\]
which contradicts $n\ge\Nrun$.
\end{proof}

This proof avoids the Subspace Theorem, and for the same $\nu\ge1$ it excludes the runs of length about $(n+1)/(\nu+1)$ or more, while Theorem~\ref{thm:stammer} with $r=n$, $s=1$ and $\eta=2/\nu$ (so $\nu_\eta=\nu$) excludes only those of length about $2(n+1)/\nu$ or more. If these digits are $0$, the same argument, with $q\mid b^n$ and $\prod_{\ell\in S}|q|_\ell=q^{-1}$, works already for $\lambda\ge\lceil n/(\nu+1)\rceil$. Part~(2) of Theorem~\ref{thm:runs} is proved in Section~\ref{sec:smaller} (Proposition~\ref{prop:ridout2}(3)), with Theorem~\ref{thm:subspace} in place of Theorem~\ref{thm:ridout}; Figure~\ref{fig:runs} compares both bounds against the earlier linear ceilings.

\begin{remark}[Digit changes]\label{rem:digitchanges}
Theorem~\ref{thm:runs} controls where the digit changes of $\bu(\xi,b)$ occur, and also implies a lower bound on their count $\mathrm{nbdc}(n,\xi,b)$ among the first $n$ digits. Write $f(m)=A\,(\log\log m)^{7/6}/(\log m)^{1/6}$, which decreases for $m\ge e^{e^7}$, and pick an explicit $m_0\ge\max(A,e^{e^7})$ with $f(m_0)\le2^{-7/6}$ and $m_0f(m_0)\ge1$. For any $n\ge m_0^2$ and any $m\in[\lceil\sqrt n\rceil,n]$ we have $f(m)\le\delta(n):=2^{1/6}f(n)\le2^{1/6}f(m_0)\le\frac12$; starting at $m_1=\lceil\sqrt n\rceil$, stepping $m\mapsto m+\lceil mf(m)\rceil$ forces a digit change in each disjoint block while increasing $\log m$ by at most $\log(1+2\delta(n))\le2\delta(n)$, so crossing $[\lceil\sqrt n\rceil,n]$ takes at least $\frac{\log(n/\lceil\sqrt n\rceil)}{2\delta(n)}-1$ steps. Hence Theorem~\ref{thm:runs}(2) yields
\[
  \mathrm{nbdc}(n,\xi,b)\ge\frac{1}{5A}\,\frac{(\log n)^{7/6}}{(\log\log n)^{7/6}}\qquad\text{for all }n\ge N_1(d,\Pxi)\text{ and all }b\ge2.
\]
Comparing with Bugeaud~\cite[Theorem~1]{Bugeaud2007}, which gives order $(\log n)^{1+1/(\omega(b)+4)}(\log\log n)^{-1/4}$ (where $\omega(b)$ is the number of distinct prime factors of $b$), Theorem~\ref{thm:runs}(2) strictly improves~\cite[Theorem~1]{Bugeaud2007} whenever $\omega(b)\ge3$ (since $1+1/(\omega(b)+4)\le8/7<7/6$). On the other hand, Bugeaud and Evertse~\cite[Theorem~3.1]{BugeaudEvertse2008} prove an effective lower bound of order $(\log n)^{3/2}/(\log\log n)^{1/2}$, which is stronger than the count above for every $b\ge2$; as Bennett and Bugeaud remark of~\cite{Bugeaud2007}~\cite[Remark~1]{BennettBugeaud2012}, such counts do ``not actually provide explicit evidence'' about the length of individual runs. The ineffective form of Theorem~\ref{thm:runs}(1), with $\nu$ arbitrary, follows from Ridout's theorem~\cite[p.~223]{Bugeaud2007}.
\end{remark}

\begin{remark}[The effective exponent of Bennett and Bugeaud]\label{rem:vbeff}
Write $\|x\|$ for the distance from $x\in\R$ to the nearest integer. Bennett and Bugeaud~\cite[p.~260]{BennettBugeaud2012} define $v_b^{\mathrm{eff}}(\xi)$ as the infimum of the real numbers $v$ for which there is an effectively computable $c(\xi,v)>0$ with $\|b^n\xi\|>c(\xi,v)\,b^{-vn}$ for every $n\ge1$; the results of Fel'dman and of Bennett and Bugeaud quoted in Section~\ref{sec:intro} give $v_b^{\mathrm{eff}}(\xi)\le d-1-\tau$ with some $\tau>0$. Fel'dman states his result for rational approximations to $\xi$, and Bennett and Bugeaud state theirs for $\|b^n\xi\|$; applied to the number $(b-1)\xi$, either gives the bound $(d-1-\tau)n+O(1)$ for runs quoted in Section~\ref{sec:intro}, since $\|(b-1)b^n\xi\|\le(b-1)b^{-\lambda}$ for a run of length $\lambda$ after position $n$.
If $\|b^n\xi\|<b^{-k}$ for an integer $k\ge1$, then the digits $u_{n+1},\dots,u_{n+k}$ are all $0$ or all $b-1$. Hence Theorem~\ref{thm:runs}(1) gives $\|b^n\xi\|\ge b^{-3-1/(\nu+1)}\,b^{-n/(\nu+1)}$ for $n\ge\Nrun(d,\Pxi,b,\nu)$, and Lemma~\ref{lem:algebraic}(3) gives $\|b^n\xi\|\ge b^{-(d-1)n}/\bigl(d(2\Pxi)^d\bigr)$ for every $n\ge1$. For $v=1/(\nu+1)$ one may take $c(\xi,v)=\frac12\min\bigl(b^{-4},\,b^{-(d-1)\Nrun}/(d(2\Pxi)^d)\bigr)$, with $\Nrun=\Nrun(d,\Pxi,b,\nu)$. So $v_b^{\mathrm{eff}}(\xi)\le1/(\nu+1)$ for every integer $\nu\ge0$; as $\|b^n\xi\|\le\frac12$, also $v_b^{\mathrm{eff}}(\xi)\ge0$, and so $v_b^{\mathrm{eff}}(\xi)=0$ for every $b\ge2$ and every real algebraic irrational $\xi$ (compare the ineffective bound $v_b(\pi)=0$, equivalently $\mu_b(\pi)=1$, proved for $\pi$ in~\cite{Yu2026a}). Moreover, applying Theorem~\ref{thm:runs}(2) with $A'=A+1$ and $k=\lfloor A'\,n(\log\log n)^{7/6}/(\log n)^{1/6}\rfloor\ge A\,n(\log\log n)^{7/6}/(\log n)^{1/6}$ gives the explicit, base-uniform bound
\[
  \|b^n\xi\|\ge b^{-A'\,n(\log\log n)^{7/6}/(\log n)^{1/6}}\qquad\text{for every }n\ge A'(d,\Pxi)\text{ and every }b\ge2.
\]
For quadratic $\xi$ this answers, in a strong form, the open problem of~\cite[p.~262]{BennettBugeaud2012}, which asks for an effectively computable $\tau(\xi)>0$ with $v_b^{\mathrm{eff}}(\xi)\le1-\tau(\xi)$ for every $b\ge2$. Like Theorem~\ref{thm:runs}(1), $v_b^{\mathrm{eff}}(\xi)=0$ rests on the effective Ridout Theorem announced in~\cite{Alpoge2026}, or, by Proposition~\ref{prop:ridout2}(2), on the effective Subspace Theorem alone.
\end{remark}

\section{Continued fractions}\label{sec:cf}

\subsection{Setup}
Let $\xi=[a_0;a_1,a_2,\dots]$ be as in Section~\ref{sec:prelim}, with convergents $p_k/q_k$, and put $\xi'=\xi-a_0=[0;a_1,a_2,\dots]\in(0,1)$, whose convergents are $p'_k/q_k$ with $p'_k=p_k-a_0q_k$ and $0\le p'_k\le q_k$. Then $\Q(\xi')=\Q(\xi)$ and $P_{\xi'}(X)=P_\xi(X+a_0)$; as $|a_0|\le|\xi|+1\le\Pxi+1$,
\begin{equation}\label{eq:Pprime}
  \|P_{\xi'}\|_1\le\Pxi(2+\Pxi)^d\le\mathcal P_1:=(2\Pxi)^{d+1}.
\end{equation}
We use the following standard facts, with $\phi=(1+\sqrt5)/2$ and $k\ge0$:
\begin{equation}\label{eq:cf-facts}
  q_{k+1}\ge q_k,\quad q_k\ge\phi^{k-1}\ (k\ge1),\quad |q_k\xi'-p'_k|<\frac1{q_{k+1}}\le\frac1{q_k},\quad \gcd(q_k,q_{k+1})=\gcd(p'_k,q_k)=1 .
\end{equation}
Let $J(a)=\bigl(\begin{smallmatrix}a&1\\1&0\end{smallmatrix}\bigr)$. Then $J(a_1)\cdots J(a_k)=\bigl(\begin{smallmatrix}q_k&q_{k-1}\\p'_k&p'_{k-1}\end{smallmatrix}\bigr)$, with $q_{-1}=0$ and $p'_{-1}=1$ (and $q_0=1$, $p'_0=0$), and $\Gamma_k=\bigl(\begin{smallmatrix}p'_k&p'_{k-1}\\q_k&q_{k-1}\end{smallmatrix}\bigr)$, which is $J(a_1)\cdots J(a_k)$ with its rows exchanged, so that $\Gamma_{r+k}=\Gamma_r\,J(a_{r+1})\cdots J(a_{r+k})$. The matrix $\Gamma_k$ has determinant $(-1)^{k-1}$ and acts on $\theta>0$ by $\Gamma_k\cdot\theta=(p'_k\theta+p'_{k-1})/(q_k\theta+q_{k-1})=[0;a_1,\dots,a_k,\theta]$. For $r\ge0$ let $\xi_r=[0;a_{r+1},a_{r+2},\dots]$, with convergents $p_k(\xi_r)/q_k(\xi_r)$, so that $J(a_{r+1})\cdots J(a_{r+k})=\bigl(\begin{smallmatrix}q_k(\xi_r)&q_{k-1}(\xi_r)\\p_k(\xi_r)&p_{k-1}(\xi_r)\end{smallmatrix}\bigr)$. Multiplying the matrices $J(a_j)$ in two groups gives $q_{r+k}=q_rq_k(\xi_r)+q_{r-1}p_k(\xi_r)$, hence
\begin{equation}\label{eq:shift}
  q_r\,q_k(\xi_r)\le q_{r+k}\le2q_r\,q_k(\xi_r),\qquad q_{r+k}\ge\phi^{k-1}q_r\quad(k\ge1).
\end{equation}
Finally, if two irrational numbers in $(0,1)$ have the same first $k\ge1$ partial quotients, both lie between $p'_k/q_k$ and $p'_{k-1}/q_{k-1}$, so their distance is at most $1/(q_kq_{k-1})$.

All bounds below are stated in terms of a number $\mathcal P\ge2$ with $\|P_{\xi'}\|_1\le\mathcal P$; by~\eqref{eq:Pprime} one may take $\mathcal P=\mathcal P_1$. Every bound increases with $\mathcal P$. With $d$ fixed as above, we write
\begin{align}
  Z_1(d,\mathcal P)&=d!\,\exp\Bigl(6400\,d!\,\bigl(1+\tfrac2d\log\mathcal P\bigr)\Bigr),\qquad H_2(d,\mathcal P)=\log(2Z_1)+\tfrac2d\log\mathcal P,\label{eq:Z1}\\
  Z_2(d,\mathcal P)&=d!\,\exp\bigl(1024\,d!\,(1+H_2)\bigr),\qquad Z_{\mathrm{pal}}(d,\mathcal P)=d!\,\exp\Bigl(1024\,d!\,\bigl(1+\tfrac1d\log\mathcal P\bigr)\Bigr),\label{eq:Z2}\\
  \Lambda(m,R,\nu,H,\mathcal P)&=\exp\Bigl[C_{\mathrm{sub}}(m,R,d!,\nu)\Bigl(1+H+6(d!)^2\log\bigl(d\cdot d!\,\mathcal P\bigr)\Bigr)\Bigr],\label{eq:Lambda}
\end{align}
where $\Lambda$ (which also depends on $d$) is the bound for $\|\bx\|_\infty$ that results when~\eqref{eq:transfer-height} fails, for $\bx\in\Z^m$, $R$ forms, $S=\emptyset$ and $H_0=H$. Note $4^3\cdot4^2=1024$ and $4^4\cdot5^2=6400$. Figure~\ref{fig:cf} summarizes the matrix and Subspace reductions used in the three parts of Theorem~\ref{thm:cf}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,lab/.style={font=\footnotesize},tiny/.style={font=\scriptsize}]
\begin{scope}[shift={(0,0)}]
  \node[font=\footnotesize\bfseries] at (3.625,7.55) {Palindromes (Theorem~\ref{thm:cf}(1))};
  \draw[black!40,rounded corners=2.5pt] (0,0) rectangle (7.25,7.25);

  \node[tiny,text=black!70] at (3.625,6.92) {Example palindrome $a_1\cdots a_5 = 1,2,3,2,1$};
  \foreach \k/\val in {0/1,1/2,2/3,3/2,4/1}{
    \fill[priorgreen!65] (1.450+\k*0.90,6.16) rectangle (2.200+\k*0.90,6.66);
    \draw[newgreen!75!black,line width=0.7pt] (1.450+\k*0.90,6.16) rectangle (2.200+\k*0.90,6.66);
    \node[font=\footnotesize\bfseries] at (1.825+\k*0.90,6.41) {\val};
  }
  \draw[<->,newgreen!80!black,line width=0.7pt] (1.825,6.10) .. controls (1.825,5.66) and (5.425,5.66) .. (5.425,6.10);
  \draw[<->,newgreen!80!black,line width=0.7pt] (2.725,6.10) .. controls (2.725,5.86) and (4.525,5.86) .. (4.525,6.10);
  \node[tiny,text=newgreen!80!black,inner sep=1.5pt] (sym) at (3.625,5.48) {symmetric: $J(a_1)\cdots J(a_s)$ equals its transpose};

  \node[draw=newgreen!65!black,rounded corners=2.5pt,fill=priorgreen!22,line width=0.7pt,inner sep=4.5pt,tiny,align=center] (mat) at (3.625,4.16) {%
    $J(1)J(2)J(3)J(2)J(1) = \bigl(\begin{smallmatrix} 33 & \mathbf{23} \\ \mathbf{23} & 16 \end{smallmatrix}\bigr)$\\[2.5pt]
    $\implies\ \mathbf{q_4 = p'_5 = 23}$ \ (in general $q_{s-1}=p'_s$)};

  \node[draw=newgreen!65!black,rounded corners=2.5pt,fill=priorgreen!22,line width=0.7pt,inner sep=5pt,tiny,align=center] (step) at (3.625,2.14) {%
    3-var Subspace on $\bx=(q_s,q_{s-1},p'_{s-1})$:\\[2pt]
    $z_1q_s+z_2q_{s-1}+z_3p'_{s-1}=0$\\[2pt]
    $\implies\ |F(\xi')|\le 3Z_{\mathrm{pal}}/q_s^2$};

  \node[draw=newgreen!85!black,fill=newgreen!90!black,text=white,rounded corners=2.5pt,font=\scriptsize\bfseries,inner xsep=8pt,inner ysep=2.8pt,minimum height=18pt] (lpill)
    at (3.625,0.44) {$d\ge3$ quadratic Liouville $\implies q_s\le Q_{\mathrm{pal}}$};

  \draw[->,black!65,line width=0.8pt,shorten <=4pt,shorten >=4pt] (sym.south) -- (mat.north);
  \draw[->,black!65,line width=0.8pt,shorten <=4pt,shorten >=4pt] (mat.south) -- (step.north);
  \draw[->,black!65,line width=0.8pt,shorten <=4pt,shorten >=4pt] (step.south) -- (lpill.north);
\end{scope}

\begin{scope}[shift={(7.65,0)}]
  \node[font=\footnotesize\bfseries] at (3.85,7.55) {Stammering $WUV$ (Theorem~\ref{thm:cf}(2)--(3))};
  \draw[black!40,rounded corners=2.5pt] (0,0) rectangle (7.70,7.25);

  \fill[white] (0.55,6.36) rectangle (1.95,6.84);
  \fill[newgreen!25] (1.95,6.36) rectangle (3.75,6.84);
  \fill[newgreen!9] (3.75,6.36) rectangle (6.60,6.84);
  \draw[black!55,line width=0.6pt] (0.55,6.36) rectangle (6.60,6.84);
  \draw[black!85,line width=1.15pt] (1.95,6.36) -- (1.95,6.84);
  \draw[newgreen!85!black,densely dashed,line width=1.1pt] (3.75,6.36) -- (3.75,6.84);
  \node[tiny,text=black] at (1.25,6.60) {$W$ ($r$)};
  \node[tiny,text=black] at (2.85,6.60) {$U$ ($s$)};
  \node[tiny,text=newgreen!85!black] at (5.175,6.60) {$V\subset U^\infty$ ($|V|=t$)};
  \node[tiny] at (6.95,6.60) {$\cdots$};
  \node[tiny,text=black!75,align=center] (per) at (3.85,5.84) {Periodic quadratic $\beta'=[0;W\overline{U}]$ fixed by\\[-1pt]$G=\Gamma_{r+s}\Gamma_r^{-1}$ ($\det G=\pm1,\ \operatorname{tr}G\ge1$)};

  \draw[newgreen!65!black,rounded corners=2.5pt,fill=priorgreen!22,line width=0.7pt] (0.16,1.42) rectangle (3.74,4.80);
  \node[tiny,font=\scriptsize\bfseries,text=newgreen!85!black,anchor=north] at (1.95,4.68) {Initial ($r=0$)};
  \node[tiny,align=left,anchor=north west] at (0.24,4.30) {%
    1.\;4-var Subspace on\\[-1pt]
    \hspace{0.7em}$\bx=(q_s,q_{s-1},p'_s,p'_{s-1})$\\[-1pt]
    \hspace{0.7em}$\implies\bz\cdot\bx=0$\\[3pt]
    2.\;Eliminate 1 coord.\\[-1pt]
    \hspace{0.7em}$\implies$ 3-var Subspace\\[3pt]
    3.\;Eliminate $q_{s-1}$:\\[-1pt]
    \hspace{0.7em}$|F_{1,2}(\xi')|\ll q_s^{-2}$};

  \draw[newgreen!65!black,rounded corners=2.5pt,fill=priorgreen!22,line width=0.7pt] (3.96,1.42) rectangle (7.54,4.80);
  \node[tiny,font=\scriptsize\bfseries,text=newgreen!85!black,anchor=north] at (5.75,4.68) {General ($r\ge1$)};
  \node[tiny,align=left,anchor=north west] at (4.06,4.30) {%
    1.\;Reduce to $a_r\ne a_{r+s}$;\\[-1pt]
    \hspace{0.7em}$|g_{21}|\gg q_rq_{r+s}/\bar a^3$\\[3pt]
    2.\;4-var Subspace on $G$\\[-1pt]
    \hspace{0.7em}$\implies F_z(\xi')\ne0$\\[-1pt]
    \hspace{0.7em}$\implies q_r\le Q_W$\\[3pt]
    3.\;Apply $r=0$ to tail $\xi_r$};

  \node[draw=newgreen!85!black,fill=newgreen!90!black,text=white,rounded corners=2.5pt,font=\scriptsize\bfseries,inner xsep=5pt,inner ysep=2.8pt,minimum height=18pt] (rpill)
    at (3.85,0.44) {$d\ge3$ Liouville $\implies s+t\le S_0,\ r+s+t\le S_{\mathrm{CF}}$};

  \draw[->,black!65,line width=0.8pt,shorten <=4pt,shorten >=4pt] (2.42,5.45) -- (1.95,4.80);
  \draw[->,black!65,line width=0.8pt,shorten <=4pt,shorten >=4pt] (5.28,5.45) -- (5.75,4.80);
  \draw[->,black!65,line width=0.8pt,shorten <=4pt,shorten >=4pt] (1.95,1.42) -- (2.42,0.77);
  \draw[->,black!65,line width=0.8pt,shorten <=4pt,shorten >=4pt] (5.75,1.42) -- (5.28,0.77);
\end{scope}
\end{tikzpicture}
\caption{Matrix and Subspace mechanisms for continued fractions of degree $d\ge3$ (Theorem~\ref{thm:cf}). Left: a palindromic prefix makes the convergent product $J(a_1)\cdots J(a_s)$ symmetric, forcing $q_{s-1}=p'_s$ (illustrated for $1,2,3,2,1$, where $q_4=p'_5=23$) and reducing the four convergent coordinates to a $3$-variable Subspace inequality. Right: a stammering prefix $WUV$ produces a periodic quadratic irrational $\beta'=[0;W\overline{U}]$ fixed by $G=\Gamma_{r+s}\Gamma_r^{-1}$; in the initial case $r=0$, successive $4$- and $3$-variable Subspace inequalities bound $q_s\le Q_{\mathrm{CF}}$ and quadratic Liouville (Lemma~\ref{lem:algebraic}(4)) bounds $s+t\le S_0$, while for $r\ge1$ a $4$-variable Subspace inequality bounds $q_r\le Q_W$ and reduces the tail $\xi_r$ to $r=0$, yielding $r+s+t\le S_{\mathrm{CF}}$.}
\label{fig:cf}
\end{figure}

\subsection{Palindromes}
Put $Z_{\mathrm{pal}}=Z_{\mathrm{pal}}(d,\mathcal P_1)$ and
\begin{equation}\label{eq:Qpal}
  Q_{\mathrm{pal}}(d,\Pxi)=\max\Bigl(\Lambda\bigl(3,2d+1,1,\tfrac1d\log\mathcal P_1,\mathcal P_1\bigr),\ \bigl(3Z_{\mathrm{pal}}(3Z_{\mathrm{pal}}\mathcal P_1^4)^d\bigr)^{1/2}\Bigr).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:cf}(1)]
Let $a_1\cdots a_s$ be a palindrome. Then $J(a_1)\cdots J(a_s)$ equals its transpose $J(a_s)\cdots J(a_1)$, so $q_{s-1}=p'_s$. The vector $\bx=(q_s,q_{s-1},p'_{s-1})$ is primitive with $\|\bx\|_\infty=q_s$. Take
\[
  L_1(\bx)=x_1,\qquad L_2(\bx)=\xi'x_2-x_3,\qquad L_3(\bx)=\xi'x_1-x_2,
\]
with determinant $-1$; these forms and their conjugates give $R=2d+1$ distinct forms, and $H_0=h(1,\xi')\le\frac1d\log\mathcal P_1$. By~\eqref{eq:cf-facts}, $|L_2(\bx)|=|q_{s-1}\xi'-p'_{s-1}|<q_s^{-1}$ and $|L_3(\bx)|=|q_s\xi'-p'_s|<q_s^{-1}$, so $\prod_i|L_i(\bx)|<q_s^{-1}\le\|\bx\|_\infty^{-1/2}$. If~\eqref{eq:transfer-height} fails (with $m=3$, $\nu=1$, $S=\emptyset$), then $q_s\le\Lambda(3,2d+1,1,\frac1d\log\mathcal P_1,\mathcal P_1)$. Otherwise Lemma~\ref{lem:transfer}, applied to $\xi'$, gives a primitive $\bz\in\Z^3$ with $\|\bz\|_\infty\le Z_{\mathrm{pal}}$ and $z_1q_s+z_2q_{s-1}+z_3p'_{s-1}=0$. Substituting $q_{s-1}=p'_s=\xi'q_s-L_3(\bx)$ and $p'_{s-1}=\xi'q_{s-1}-L_2(\bx)=\xi'^2q_s-\xi'L_3(\bx)-L_2(\bx)$ and dividing by $q_s$, we get for $F(X)=z_3X^2+z_2X+z_1$
\[
  |F(\xi')|=\frac{|z_2L_3(\bx)+z_3(\xi'L_3(\bx)+L_2(\bx))|}{q_s}\le\frac{3Z_{\mathrm{pal}}}{q_s^2}.
\]
As $F\ne0$ and $d\ge3$, Lemma~\ref{lem:algebraic}(4) gives $|F(\xi')|\ge(3Z_{\mathrm{pal}}\mathcal P_1^4)^{-d}$, and so $q_s^2\le3Z_{\mathrm{pal}}(3Z_{\mathrm{pal}}\mathcal P_1^4)^d$.
\end{proof}

\subsection{Initial stammering prefixes}
For $\eta>0$ let $\nu_\eta=\lceil2/\eta\rceil$ as in Section~\ref{sec:base}, and put
\begin{equation}\label{eq:Q0}
\begin{aligned}
  Q_0(d,\mathcal P,\eta)=\max\Bigl(&3^{2/\eta},\ \Lambda\bigl(4,2d+2,\nu_\eta,\tfrac2d\log\mathcal P,\mathcal P\bigr),\\
  &\Lambda\bigl(3,2d+1,1,H_2,\mathcal P\bigr),\ \bigl(6Z_1Z_2(9Z_1Z_2\mathcal P^4)^d\bigr)^{1/2}\Bigr),
\end{aligned}
\end{equation}
with $Z_1=Z_1(d,\mathcal P)$, $Z_2=Z_2(d,\mathcal P)$, $H_2=H_2(d,\mathcal P)$, and
\begin{align}
  Q_{\mathrm{CF}}(d,\Pxi,\eta)&=Q_0\bigl(d,\mathcal P_1,\eta\bigr)=Q_0\bigl(d,(2\Pxi)^{d+1},\eta\bigr),\label{eq:QCF}\\
  S_0(d,\Pxi,\eta)&=\frac32+\frac{\log\bigl(3Q_{\mathrm{CF}}(3Q_{\mathrm{CF}}\mathcal P_1^4)^d\bigr)}{2\log\phi}.\label{eq:S0}
\end{align}
We first prove the bound on $q_s$ in the following form: \emph{if $\|P_{\xi'}\|_1\le\mathcal P$ and $a_1a_2\cdots$ begins with $UV$, where $|U|=s$, $|V|=t$, $V$ is a prefix of $UUU\cdots$ and $q_{s+t}q_{s+t-1}\ge q_s^{2+\eta}$, then $q_s\le Q_0(d,\mathcal P,\eta)$.} Applying Lemma~\ref{lem:algebraic}(4) to the quadratic polynomial of $[0;UUU\cdots]$ then bounds $s+t\le S_0(d,\Pxi,\eta)$.

The proof applies Lemma~\ref{lem:transfer} twice. In four variables it gives an integer linear relation between $q_s$, $q_{s-1}$, $p'_s$ and $p'_{s-1}$; after this relation is used to remove one of them, a second application in three variables gives another. Eliminating $q_{s-1}$ from the two relations gives a nonzero quadratic polynomial that is too small at $\xi'$, which Lemma~\ref{lem:algebraic}(4) excludes. (The degenerate cases in which certain coordinates of the hyperplane vectors vanish bound $q_s$ directly.)

\begin{proof}[Proof of Theorem~\ref{thm:cf}(2)]
Let $\beta'=[0;UUU\cdots]$. As $\beta'=[0;a_1,\dots,a_s,1/\beta']=\Gamma_s\cdot(1/\beta')$, we get $F_0(\beta')=0$ for
\[
  F_0(X)=q_{s-1}X^2+(q_s-p'_{s-1})X-p'_s .
\]
Since $\xi'$ and $\beta'$ have the same first $s+t$ partial quotients, $|\xi'-\beta'|\le1/(q_{s+t}q_{s+t-1})$, and as $0<\xi',\beta'<1$ and $0\le p'_{s-1}\le q_{s-1}\le q_s$,
\begin{equation}\label{eq:F0}
  |F_0(\xi')|=|\xi'-\beta'|\,\bigl|q_{s-1}(\xi'+\beta')+q_s-p'_{s-1}\bigr|\le\frac{3q_s}{q_{s+t}q_{s+t-1}}\le3q_s^{-1-\eta}.
\end{equation}
Write $\delta_k=\xi'q_k-p'_k$, so that $|\delta_s|,|\delta_{s-1}|<q_s^{-1}$ by~\eqref{eq:cf-facts}. We may assume $q_s\ge3^{2/\eta}$.

\emph{Step 1: four variables.} The vector $\bx=(q_s,q_{s-1},p'_s,p'_{s-1})$ is primitive with $\|\bx\|_\infty=q_s$. Take
\[
  L_1(\bx)=x_1,\quad L_2(\bx)=x_2,\quad L_3(\bx)=\xi'x_2-x_4,\quad L_4(\bx)=\xi'x_1+\xi'^2x_2-x_3-\xi'x_4,
\]
with determinant $-1$; then $R=2d+2$, $H_0=h(1,\xi',\xi'^2)\le\frac2d\log\mathcal P$, $L_3(\bx)=\delta_{s-1}$ and $L_4(\bx)=F_0(\xi')$. By~\eqref{eq:F0},
\[
  \prod_{i=1}^4|L_i(\bx)|\le q_s\cdot q_s\cdot q_s^{-1}\cdot3q_s^{-1-\eta}=3q_s^{-\eta}\le q_s^{-\eta/2}\le\|\bx\|_\infty^{-1/(\nu_\eta+1)} .
\]
If~\eqref{eq:transfer-height} fails, then $q_s\le\Lambda(4,2d+2,\nu_\eta,\frac2d\log\mathcal P,\mathcal P)$. Otherwise Lemma~\ref{lem:transfer} gives a primitive $\bz\in\Z^4$ with $\|\bz\|_\infty\le Z_1$ and
\begin{equation}\label{eq:z-rel}
  z_1q_s+z_2q_{s-1}+z_3p'_s+z_4p'_{s-1}=0,\quad\text{that is,}\quad(z_1+z_3\xi')q_s+(z_2+z_4\xi')q_{s-1}=z_3\delta_s+z_4\delta_{s-1}.
\end{equation}

\emph{Step 2: three variables.} If $z_2=z_4=0$, then $z_3\ne0$ and $p'_s/q_s=-z_1/z_3$, so $q_s\le|z_3|\le Z_1$, as $\gcd(p'_s,q_s)=1$. If $z_3=z_4=0$, then $z_2\ne0$ and $q_s$ divides $z_2$, as $\gcd(q_s,q_{s-1})=1$; so $q_s\le Z_1$. In the remaining cases $(z_2,z_4)\ne(0,0)$ and $(z_3,z_4)\ne(0,0)$, and $z_2+z_4\xi'\ne0$ because $\xi'$ is irrational. We use~\eqref{eq:z-rel} to remove one coordinate and apply Lemma~\ref{lem:transfer} once more, with $m=3$, $\nu=1$, $S=\emptyset$, $R=2d+1$ and height at most $H_2$. If~\eqref{eq:transfer-height} fails, then $q_s\le\Lambda(3,2d+1,1,H_2,\mathcal P)$.

\emph{Case $z_3\ne0$.} Then $p'_s=-(z_1q_s+z_2q_{s-1}+z_4p'_{s-1})/z_3$. Take $\by=(q_s,q_{s-1},p'_{s-1})$, primitive with $\|\by\|_\infty=q_s$, and
\[
  L'_1(\by)=y_1,\quad L'_2(\by)=\xi'y_2-y_3,\quad L'_3(\by)=(z_1+z_3\xi')y_1+(z_2+z_3\xi'^2)y_2+(z_4-z_3\xi')y_3,
\]
so that $L'_3(\by)=z_3L_4(\bx)=z_3F_0(\xi')$. The determinant is $z_2+z_4\xi'\ne0$, and $h(1,L'_3)\le\log(2Z_1)+h(1,\xi',\xi'^2)\le H_2$ (by the triangle inequality at archimedean places and the ultrametric inequality at finite places). If $q_s\ge(3Z_1)^2$, then $\prod_i|L'_i(\by)|\le q_s\cdot q_s^{-1}\cdot3Z_1q_s^{-1-\eta}\le q_s^{-1/2}$, and Lemma~\ref{lem:transfer} gives a primitive $\bz'\in\Z^3$ with $\|\bz'\|_\infty\le Z_2$ and $z'_1q_s+z'_2q_{s-1}+z'_3p'_{s-1}=0$. If $z'_3=0$, then $q_s$ divides $z'_2$, so $q_s\le Z_2$. If $z'_3\ne0$, then $z'_1q_s+(z'_2+z'_3\xi')q_{s-1}=z'_3\delta_{s-1}$; eliminating $q_{s-1}$ with~\eqref{eq:z-rel} and dividing by $q_s$ gives, for
\[
  F_1(X)=z'_1(z_2+z_4X)-(z'_2+z'_3X)(z_1+z_3X),
\]
the bound $|F_1(\xi')|=\bigl|z'_3\delta_{s-1}(z_2+z_4\xi')-(z'_2+z'_3\xi')(z_3\delta_s+z_4\delta_{s-1})\bigr|/q_s\le6Z_1Z_2/q_s^2$. The coefficient of $X^2$ in $F_1$ is $-z'_3z_3\ne0$, and all coefficients are at most $3Z_1Z_2$ in absolute value. Lemma~\ref{lem:algebraic}(4) gives $|F_1(\xi')|\ge(9Z_1Z_2\mathcal P^4)^{-d}$, so $q_s^2\le6Z_1Z_2(9Z_1Z_2\mathcal P^4)^d$.

\emph{Case $z_3=0$.} Then $z_4\ne0$ and $z_4p'_{s-1}=-z_1q_s-z_2q_{s-1}$. Take $\by=(q_s,q_{s-1},p'_s)$, primitive with $\|\by\|_\infty=q_s$, and
\[
  L''_1(\by)=y_1,\quad L''_2(\by)=\xi'y_1-y_3,\quad L''_3(\by)=z_1y_1+(z_2+z_4\xi')y_2,
\]
so that $L''_2(\by)=\delta_s$ and $L''_3(\by)=z_4\delta_{s-1}$. The determinant is $z_2+z_4\xi'\ne0$ and the heights are at most $H_2$. If $q_s\ge Z_1^2$, then $\prod_i|L''_i(\by)|\le Z_1q_s^{-1}\le q_s^{-1/2}$, and Lemma~\ref{lem:transfer} gives a primitive $\bz''\in\Z^3$ with $\|\bz''\|_\infty\le Z_2$ and $z''_1q_s+z''_2q_{s-1}+z''_3p'_s=0$. If $z''_3=0$, then $q_s\le Z_2$ as before. If $z''_3\ne0$, then $(z''_1+z''_3\xi')q_s+z''_2q_{s-1}=z''_3\delta_s$, and eliminating $q_{s-1}$ with~\eqref{eq:z-rel} gives, for
\[
  F_2(X)=(z''_1+z''_3X)(z_2+z_4X)-z''_2z_1,
\]
the bound $|F_2(\xi')|=\bigl|z''_3\delta_s(z_2+z_4\xi')-z''_2z_4\delta_{s-1}\bigr|/q_s\le3Z_1Z_2/q_s^2$. The coefficient of $X^2$ is $z''_3z_4\ne0$ and all coefficients are at most $2Z_1Z_2$, so again $q_s^2\le6Z_1Z_2(9Z_1Z_2\mathcal P^4)^d$.

As $d\ge3$, the other bounds found along the way, namely $Z_1$, $Z_2$, $(3Z_1)^2$ and $Z_1^2$, are smaller than $(6Z_1Z_2(9Z_1Z_2\mathcal P^4)^d)^{1/2}$. So $q_s\le Q_0(d,\mathcal P,\eta)$ in all cases. Taking $\mathcal P=\mathcal P_1$ gives $q_s\le Q_{\mathrm{CF}}$. Finally, $F_0$ has leading coefficient $q_{s-1}\ge q_0=1$ (so $F_0\ne0$) and $H_{F_0}=\max(q_{s-1},q_s-p'_{s-1},p'_s)\le q_s\le Q_{\mathrm{CF}}$. Combining~\eqref{eq:F0} with Lemma~\ref{lem:algebraic}(4) and $q_{s+t}q_{s+t-1}\ge\phi^{2(s+t)-3}$ (since $s+t\ge2$) gives
\[
  \phi^{2(s+t)-3}\le q_{s+t}q_{s+t-1}\le 3Q_{\mathrm{CF}}\bigl(3Q_{\mathrm{CF}}\mathcal P_1^4\bigr)^d,
\]
whence $s+t\le S_0(d,\Pxi,\eta)$.
\end{proof}

\subsection{Stammering prefixes in general position}
For $\eta>0$ and $\bar a\ge1$ put $Z_1=Z_1(d,\mathcal P_1)$ and
\begin{align}
  Q_W&=\Bigl(12Z_1(\bar a+2)(\bar a+1)^2\bigl(6Z_1\mathcal P_1^4\bigr)^d\Bigr)^{1/2},\label{eq:QW}\\
  X_{\mathrm{CF}}&=\max\Bigl(Q_0(d,\mathcal P_1,\eta),\ (\bar a+2)(\bar a+1)^2\max\bigl(16^{2/\eta},\Lambda(4,3d+1,\nu_\eta,\tfrac2d\log\mathcal P_1,\mathcal P_1)\bigr),\notag\\
  &\qquad\quad 2Q_W^2\max\bigl(4^{2/\eta},Q_0\bigl(d,\mathcal P_1(2Q_W)^d,\eta/2\bigr)\bigr)\Bigr),\label{eq:XCF}
\end{align}
and
\begin{equation}\label{eq:SCF}
  S_{\mathrm{CF}}(d,\Pxi,\bar a,\eta)=\frac32+\frac{\log\bigl(4X_{\mathrm{CF}}(6X_{\mathrm{CF}}\mathcal P_1^4)^d\bigr)}{2\log\phi}.
\end{equation}

The proof first reduces to the case $r=0$ or $a_r\ne a_{r+s}$ (for $r=0$ this is Theorem~\ref{thm:cf}(2)). For $r\ge1$, either a four-variable system bounds $q_rq_{r+s}$ directly, or Lemma~\ref{lem:transfer} bounds $q_r$, and then Theorem~\ref{thm:cf}(2), applied to the tail $\xi_r$, bounds $q_s(\xi_r)$ and hence $q_{r+s}$. Finally Lemma~\ref{lem:algebraic}(4), applied to the quadratic polynomial of $[0;WUUU\cdots]$, bounds $r+s+t$.

\begin{proof}[Proof of Theorem~\ref{thm:cf}(3)]
Let $WUV$ be a stammering prefix of $a_1a_2\cdots$ with $a_1,\dots,a_{r+s}\le \bar a$ and $q_{r+s+t}q_{r+s+t-1}\ge(q_rq_{r+s})^{2+\eta}$, and put $\rho=r+s+t$. Let $\beta'=[0;WUUU\cdots]$.

\emph{Reduction.} While $r\ge1$ and $a_r=a_{r+s}$, replace $W$ by $a_1\cdots a_{r-1}$, $U$ by $a_r\cdots a_{r+s-1}$ and $V$ by $a_{r+s}\cdots a_{\rho}$. Because $a_r=a_{r+s}$, this is again a stammering prefix, with $r$ decreased by one, $t$ increased by one, the same $s$, $\rho$ and $\beta'$, and the same hypotheses (as $q_rq_{r+s}$ decreases). We may therefore assume that $r=0$ or $a_r\ne a_{r+s}$. We show that then
\begin{equation}\label{eq:qrqrs}
  q_rq_{r+s}\le X_{\mathrm{CF}}.
\end{equation}

If $r=0$, this is the form of Theorem~\ref{thm:cf}(2) proved above, with $\mathcal P=\mathcal P_1$. Let $r\ge1$ and $a_r\ne a_{r+s}$. Put
\[
  G=\Gamma_{r+s}\Gamma_r^{-1}=\begin{pmatrix}g_{11}&g_{12}\\g_{21}&g_{22}\end{pmatrix}=(-1)^{r-1}\begin{pmatrix}p'_{r+s}q_{r-1}-p'_{r+s-1}q_r&p'_{r+s-1}p'_r-p'_{r+s}p'_{r-1}\\ q_{r+s}q_{r-1}-q_{r+s-1}q_r&q_{r+s-1}p'_r-q_{r+s}p'_{r-1}\end{pmatrix}.
\]
Then $\det G=\pm1$, so $\bx=(g_{11},g_{12},g_{21},g_{22})$ is primitive, and each entry is a difference of two numbers in $[0,q_rq_{r+s}]$, so $\|\bx\|_\infty\le q_rq_{r+s}$. Since $\beta'=\Gamma_r\cdot\theta=\Gamma_{r+s}\cdot\theta$ with $\theta=[a_{r+1};a_{r+2},\dots,a_{r+s},a_{r+1},\dots]$, the $(r+1)$-st complete quotient of $\beta'$, we have $G\cdot\beta'=\beta'$, that is, $F(\beta')=0$ for $F(X)=g_{21}X^2+(g_{22}-g_{11})X-g_{12}$. Moreover $G=\Gamma_r\,J(a_{r+1})\cdots J(a_{r+s})\,\Gamma_r^{-1}$ is conjugate to $J(a_{r+1})\cdots J(a_{r+s})$, whose trace is at least $1$.

\emph{A lower bound for $|g_{21}|$.} We have $q_{k-1}/q_k=1/(a_k+\psi_k)$ with $\psi_k=q_{k-2}/q_{k-1}\in[0,1]$, $a_k+\psi_k\le\bar a+1$ for $1\le k\le r+s$, and $\psi_k\ge1/(\bar a+1)$ for $2\le k\le r+s$. Let $\psi=\psi_r$ and $\psi'=\psi_{r+s}$. If $|a_{r+s}-a_r|\ge2$, then $|a_{r+s}+\psi'-a_r-\psi|\ge1$. If $a_{r+s}=a_r+1$, it is at least $\psi'\ge1/(\bar a+1)$. If $a_{r+s}=a_r-1$, it is at least $1-\psi'$, and $\psi'\le(\bar a+1)/(\bar a+2)$: for $r+s\ge3$ because $\psi'=1/(a_{r+s-1}+\psi_{r+s-1})$, and for $r+s=2$ because then $\psi'=1/a_1$ with $a_1=a_2+1\ge2$. Using $\bigl|\frac{q_{r-1}}{q_r}-\frac{q_{r+s-1}}{q_{r+s}}\bigr|=\bigl|\frac{1}{a_r+\psi}-\frac{1}{a_{r+s}+\psi'}\bigr|=\frac{|a_{r+s}+\psi'-a_r-\psi|}{(a_r+\psi)(a_{r+s}+\psi')}$, in all cases
\[
  |g_{21}|=q_rq_{r+s}\Bigl|\frac{q_{r-1}}{q_r}-\frac{q_{r+s-1}}{q_{r+s}}\Bigr|\ge\frac{q_rq_{r+s}}{(\bar a+2)(\bar a+1)^2}.
\]

\emph{Four variables.} Take
\[
  L_1(\bx)=x_3,\quad L_2(\bx)=x_1-\xi'x_3,\quad L_3(\bx)=\xi'x_3+x_4,\quad L_4(\bx)=-\xi'^2x_3+\xi'(x_1-x_4)+x_2,
\]
with determinant $-1$; then $R=3d+1$ and $H_0\le\frac2d\log\mathcal P_1$. With $\delta_k=\xi'q_k-p'_k$ we find $|L_2(\bx)|=|q_{r-1}\delta_{r+s}-q_r\delta_{r+s-1}|\le2q_r/q_{r+s}$ and $|L_3(\bx)|=|q_{r+s}\delta_{r-1}-q_{r+s-1}\delta_r|\le2q_{r+s}/q_r$. Further $L_4(\bx)=-F(\xi')=-(\xi'-\beta')\bigl(g_{21}(\xi'+\beta')+g_{22}-g_{11}\bigr)$, so $|L_4(\bx)|\le4q_rq_{r+s}/(q_{\rho}q_{\rho-1})$, and
\[
  \prod_{i=1}^4|L_i(\bx)|\le\frac{16\,q_r^2q_{r+s}^2}{q_{\rho}q_{\rho-1}}\le16(q_rq_{r+s})^{-\eta}\le16\|\bx\|_\infty^{-\eta}.
\]
If $\|\bx\|_\infty<16^{2/\eta}$, or if~\eqref{eq:transfer-height} fails, then $q_rq_{r+s}\le(\bar a+2)(\bar a+1)^2|g_{21}|\le(\bar a+2)(\bar a+1)^2\|\bx\|_\infty$ gives~\eqref{eq:qrqrs}. Otherwise the product is at most $\|\bx\|_\infty^{-1/(\nu_\eta+1)}$, and Lemma~\ref{lem:transfer} gives a primitive $\bz\in\Z^4$ with $\|\bz\|_\infty\le Z_1$ and $\bz\cdot\bx=0$. Writing $x_3=L_1$, $x_1=L_2+\xi'L_1$, $x_4=L_3-\xi'L_1$ and $x_2=L_4-\xi'^2L_1-\xi'L_2+\xi'L_3$, this becomes
\[
  F_z(\xi')\,g_{21}+(z_1-z_2\xi')L_2(\bx)+(z_2\xi'+z_4)L_3(\bx)+z_2L_4(\bx)=0,\qquad F_z(X)=-z_2X^2+(z_1-z_4)X+z_3 .
\]
If $F_z=0$, then $z_2=z_3=0$ and $z_1=z_4\ne0$, so $g_{11}+g_{22}=0$, which contradicts $\operatorname{tr}G\ge1$. So $F_z\ne0$, and Lemma~\ref{lem:algebraic}(4) gives $|F_z(\xi')|\ge(6Z_1\mathcal P_1^4)^{-d}$. As $q_r\le q_{r+s}$ and $q_rq_{r+s}\le q_{\rho}q_{\rho-1}$, the last three terms are at most $12Z_1q_{r+s}/q_r$ in absolute value, and with the lower bound for $|g_{21}|$ we get $q_r\le Q_W$.

\emph{The tail.} The number $\xi_r$ is algebraic of degree $d$ with $\Q(\xi_r)=\Q(\xi)$, its continued fraction begins with $UV$, and $\|P_{\xi_r}\|_1\le\|P_{\xi'}\|_1(2q_r)^d\le\mathcal P_1(2Q_W)^d$ (since clearing denominators in $P_{\xi'}\bigl((p'_r+p'_{r-1}Y)/(q_r+q_{r-1}Y)\bigr)$ produces a nonzero integer polynomial vanishing at $\xi_r$, of degree at most $d=\deg P_{\xi_r}$ and $\ell^1$-norm at most $\|P_{\xi'}\|_1(q_r+q_{r-1})^d$, which is therefore a nonzero integer multiple of the primitive minimal polynomial $P_{\xi_r}$). By~\eqref{eq:shift},
\[
  4q_r^2\,q_{s+t}(\xi_r)\,q_{s+t-1}(\xi_r)\ge q_{\rho}q_{\rho-1}\ge(q_rq_{r+s})^{2+\eta}\ge q_r^{4+2\eta}q_s(\xi_r)^{2+\eta},
\]
so $q_{s+t}(\xi_r)q_{s+t-1}(\xi_r)\ge q_s(\xi_r)^{2+\eta/2}$ if $q_s(\xi_r)\ge4^{2/\eta}$. Theorem~\ref{thm:cf}(2), in the form proved above, gives $q_s(\xi_r)\le\max(4^{2/\eta},Q_0(d,\mathcal P_1(2Q_W)^d,\eta/2))$, and $q_rq_{r+s}\le2q_r^2q_s(\xi_r)$ gives~\eqref{eq:qrqrs}.

\emph{Conclusion.} For $r\ge1$ the polynomial $F$ is not zero, as $g_{21}\ne0$, and its coefficients are at most $2q_rq_{r+s}\le2X_{\mathrm{CF}}$; for $r=0$ we use $F_0$ instead, with coefficients at most $q_s$. As $|F(\xi')|\le4q_rq_{r+s}/(q_{\rho}q_{\rho-1})$, Lemma~\ref{lem:algebraic}(4) gives $\phi^{2\rho-3}\le q_{\rho}q_{\rho-1}\le4X_{\mathrm{CF}}(6X_{\mathrm{CF}}\mathcal P_1^4)^d$, hence $\rho\le S_{\mathrm{CF}}$. As $\rho$ was not changed by the reduction, $r+s+t\le S_{\mathrm{CF}}$ for the original prefix.
\end{proof}

\begin{remark}[The growth conditions]\label{rem:growth}
(1) In Theorem~\ref{thm:cf}(2), if $t\ge s$ then $a_{s+1}\cdots a_{2s}=U$, so $q_{2s}\ge q_s\,q_s(\xi_s)=q_s^2$ by~\eqref{eq:shift}, and $q_{s+t}q_{s+t-1}\ge q_{2s}q_{2s-1}\ge q_s^3$: the condition holds with $\eta=1$, with no hypothesis on the partial quotients. This is an effective form of the first statement of~\cite[Theorem~1]{AdamczewskiBugeaud2005}, whose authors point out that it needs no condition on the growth of the $q_k$. (2) If $a_1,\dots,a_{r+s}\le \bar a$, then $q_rq_{r+s}\le(\bar a+1)^{2r+s}$ and $q_{r+s+t}q_{r+s+t-1}\ge\phi^{2t-3}q_{r+s}^2$ by~\eqref{eq:shift}, so the condition of Theorem~\ref{thm:cf}(3) holds whenever
\[
  t\ge\frac{\log(\bar a+1)}{\log\phi}\,r+\frac{\eta\log(\bar a+1)}{2\log\phi}\,(2r+s)+2 .
\]
For $r=0$ this asks that $t\ge\frac{\eta\log(\bar a+1)}{2\log\phi}\,s+2$; compare the second statement of~\cite[Theorem~1]{AdamczewskiBugeaud2005}, which assumes that $(q_k^{1/k})$ is bounded. For $r>0$ compare~\cite[Theorem~2]{AdamczewskiBugeaud2005}, which assumes growth conditions on the whole sequence $(q_k)$.
\end{remark}

\begin{remark}[Partial quotients]\label{rem:roth}
The effective Roth Theorem of~\cite{Alpoge2026} (quoted in Appendix~\ref{app:lean}) states: if $f\in\Z[X]$ is irreducible over $\Q$ of degree $e\ge2$, $f(\xi)=0$, $\nu\ge0$, and $x,y$ are integers with $y>0$ and $\log y\ge C_{\mathrm{Roth}}(e,\nu)(1+\log\|f\|_1)$, where
\[
  C_{\mathrm{Roth}}(e,\nu)=2^{2^{64}(\nu+1)^6\left(\lfloor\log_2(e(\nu+1))\rfloor+2\right)^5},
\]
then $|\xi-x/y|>y^{-2-1/(\nu+1)}$. Since $|\xi-p_k/q_k|<1/(a_{k+1}q_k^2)$, it follows that $a_{k+1}<q_k^{1/(\nu+1)}$ whenever $\log q_k\ge C_{\mathrm{Roth}}(d,\nu)(1+\log\Pxi)$, in particular for every $k\ge1+C_{\mathrm{Roth}}(d,\nu)(1+\log\Pxi)/\log\phi$. This is an effective form of the consequence $a_{k+1}<q_k^{\varepsilon}$ of Roth's theorem~\cite{Roth1955}; it holds for every $d\ge2$.
\end{remark}

\section{Smaller bounds from the Subspace Theorem alone}\label{sec:smaller}

The bounds of Sections~\ref{sec:base}--\ref{sec:runs} are explicit but very large. In Theorem~\ref{thm:complexity}(1), $\eta=1/C$ and $\nu_\eta=\lceil2C\rceil$, and $C_{\mathrm{Rid}}(d,\lceil2C\rceil)$ is a tower of three exponentials in a power of $C$. Bugeaud's explicit bounds~\cite{Bugeaud2008} are much smaller, but they reach only the slope $1+1/M$. The triple exponential comes from Theorem~\ref{thm:ridout}, and it can be avoided: Theorem~\ref{thm:subspace} with $m=2$ also gives an effective Ridout theorem, with a threshold only singly exponential in $\nu$ (Figure~\ref{fig:runs}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,lab/.style={font=\footnotesize},tiny/.style={font=\scriptsize}]
\begin{scope}[shift={(0,0)}]
  \node[font=\footnotesize\bfseries] at (3.725,4.82) {Equal-digit run ratio $\lambda(n)/n$ (Thm.~\ref{thm:runs})};
  \draw[black!40,rounded corners=2.5pt] (0,0) rectangle (7.45,4.52);
  \fill[newgreen!22]
    (2.45,3.26) -- (2.90,2.80) -- (3.42,2.46) -- (4.02,2.16) -- (4.70,1.92) -- (5.45,1.72) -- (6.25,1.56) -- (7.05,1.44)
    -- (7.05,3.26) -- cycle;
  \fill[white] (1.72,3.26) rectangle (7.05,3.86);
  \fill[pattern={Lines[angle=45,distance=5.5pt,line width=0.35pt]},pattern color=black!28] (1.72,3.26) rectangle (7.05,3.86);
  \draw[->,black!65,line width=0.65pt] (1.72,0.72) -- (7.18,0.72);
  \node[tiny,text=black,anchor=base east] at (7.18,0.40) {$\log n$};
  \draw[->,black!65,line width=0.65pt] (1.72,0.72) -- (1.72,4.28);
  \node[tiny,text=black,anchor=west] at (1.80,4.18) {$\lambda(n)/n$};
  \draw[black!55] (1.65,3.86) -- (1.72,3.86);
  \node[tiny,anchor=east] at (1.62,3.86) {$d-1$};
  \draw[black!55] (1.65,3.26) -- (1.72,3.26);
  \node[tiny,anchor=east] at (1.62,3.26) {$d-1-\tau$};
  \draw[black!55] (1.65,1.92) -- (1.72,1.92);
  \node[tiny,anchor=east] at (1.62,1.92) {$\tfrac{1}{\nu+1}$};
  \draw[black!55] (1.65,0.72) -- (1.72,0.72);
  \node[tiny,anchor=east] at (1.62,0.72) {$0$};
  \draw[black!55] (5.25,0.65) -- (5.25,0.72);
  \draw[black!55,line width=0.8pt] (1.72,3.86) -- (7.05,3.86);
  \node[tiny,text=black!65,anchor=south east] at (7.05,3.88) {Liouville};
  \draw[black!60,dashed,line width=0.95pt] (1.72,3.26) -- (7.05,3.26);
  \node[tiny,text=black!80,fill=white,inner sep=1.5pt,anchor=center] at (4.42,3.56) {Fel'dman / Bennett--Bugeaud};
  \draw[black!40,dotted,line width=0.55pt] (1.72,1.92) -- (5.25,1.92);
  \draw[black!40,dotted,line width=0.55pt] (5.25,0.72) -- (5.25,1.92);
  \draw[black!75,densely dotted,line width=1.05pt] (5.25,1.92) -- (7.05,1.92);
  \node[tiny,text=black,anchor=base] at (5.25,0.40) {$\log\Nrun(\nu)$};
  \node[tiny,text=black!80,anchor=south east] at (7.05,1.96) {Thm.~\ref{thm:runs}(1)};
  \draw[newgreen,line width=1.45pt]
    plot[smooth] coordinates {(2.45,3.26) (2.90,2.80) (3.42,2.46) (4.02,2.16) (4.70,1.92) (5.45,1.72) (6.25,1.56) (7.05,1.44)};
  \node[tiny,text=newgreen!85!black,align=center,inner sep=1.2pt] at (5.05,2.84) {\textbf{excluded by}\\[-1pt]\textbf{Theorem~\ref{thm:runs}(2)}};
  \node[tiny,text=newgreen!85!black,anchor=west] at (1.92,1.22) {$A\frac{(\log\log n)^{7/6}}{(\log n)^{1/6}}\to 0$};
\end{scope}

\begin{scope}[shift={(7.85,0)}]
  \node[font=\footnotesize\bfseries] at (3.725,4.82) {Threshold: Ridout vs.\ Prop.~\ref{prop:ridout2} ($m=2$)};
  \draw[black!40,rounded corners=2.5pt] (0,0) rectangle (7.45,4.52);
  \draw[->,black!65,line width=0.65pt] (0.95,0.72) -- (7.10,0.72);
  \node[tiny,text=black,anchor=base east] at (7.10,0.40) {$C$};
  \draw[->,black!65,line width=0.65pt] (0.95,0.72) -- (0.95,4.28);
  \node[tiny,text=black,anchor=west] at (1.03,4.18) {$\log\log\Ncomp(C)$};
  \draw[failred,dashed,line width=1.25pt]
    plot[smooth] coordinates {(1.30,1.68) (1.92,1.96) (2.52,2.36) (3.08,2.92) (3.55,3.56) (3.80,4.02)};
  \node[tiny,text=failred,anchor=west,align=left] at (3.98,3.66) {via Theorem~\ref{thm:ridout} ($C_{\mathrm{Rid}}$)\\[1.5pt](triple exp.\ in $C^2$)};
  \draw[newgreen,line width=1.45pt]
    plot[smooth] coordinates {(1.30,1.12) (2.15,1.52) (3.20,1.86) (4.35,2.10) (5.65,2.30) (7.00,2.46)};
  \node[tiny,text=newgreen!85!black,anchor=north east,align=right] at (7.04,1.72) {\textbf{Proposition~\ref{prop:ridout2}} (single exp.)\\[2.5pt]$\log\Ncomp^{\mathrm{sub}}\ll C^6(1+\log C)^7$};
  \draw[->,black!75,line width=0.95pt] (3.48,3.26) -- (3.48,2.04);
  \node[tiny,text=black!75,anchor=west,align=left] at (3.64,2.86) {drops $2$\\[-1pt]exponentials};
\end{scope}
\end{tikzpicture}
\caption{Left: schematic comparison of effective upper bounds on the equal-digit run ratio $\lambda(n)/n$, where $\lambda(n)$ is the length of the run of equal digits starting at position $n+1$ (Theorem~\ref{thm:runs}). Linear forms in logarithms (Fel'dman~\cite{Feldman1971} for $d\ge3$; Bennett--Bugeaud~\cite{BennettBugeaud2012} for $d=2$) lower Liouville's ceiling $d-1$ by a small $\tau>0$; Theorem~\ref{thm:runs}(1) pushes the ceiling down to $1/(\nu+1)+O(1/n)$ for $n\ge\Nrun(\nu)$ (additive $O(1/n)$ terms omitted in the schematic), and Theorem~\ref{thm:runs}(2) drives it explicitly to $0$ uniformly in $b\ge2$. Right: replacing Theorem~\ref{thm:ridout} by the $m=2$ Subspace bound of Proposition~\ref{prop:ridout2} collapses the triple-exponential complexity threshold to a single exponential $\log\Ncomp^{\mathrm{sub}}\ll C^6(1+\log C)^7$.}
\label{fig:runs}
\end{figure}

\begin{proposition}\label{prop:ridout2}
Let $\xi$ be as in Section~\ref{sec:prelim}, let $\nu\ge0$ be an integer and let $S$ be a finite set of primes.
\begin{enumerate}
  \item For all coprime integers $x,y$ with $y>0$, $|\xi-x/y|\le1$ and $|\xi-x/y|\prod_{\ell\in S}|x|_\ell|y|_\ell\le y^{-2-1/(\nu+1)}$, we have
  \begin{equation}\label{eq:ridout2}
    \log y\le C_{\mathrm{sub}}(2,d+2,d!,\nu+1)\Bigl(1+\tfrac1d\log\Pxi+6(d!)^2\log\bigl(d\cdot d!\,\Pxi\bigr)+d!\sum_{\ell\in S}\log\ell\Bigr).
  \end{equation}
  \item Let $b\ge2$. Theorems~\ref{thm:stammer}, \ref{thm:complexity}(1) and~\ref{thm:runs}(1) remain true if $C_{\mathrm{Rid}}(d,\nu)\bigl(1+\log\Pxi+\log b\bigr)$ is replaced, in~\eqref{eq:Nrid} with $\nu=\nu_\eta$ and in~\eqref{eq:Nrun}, by the right side of~\eqref{eq:ridout2} with $\sum_{\ell\in S}\log\ell$ replaced by $\log b$. Let $\Ncomp^{\mathrm{sub}}(d,\Pxi,b,C)$ and $\Nrun^{\mathrm{sub}}(d,\Pxi,b,\nu)$ denote the resulting thresholds.
  \item For all $C\ge1$ and all $b\ge2$,
  \[
    \log\Ncomp^{\mathrm{sub}}(d,\Pxi,b,C)\le K_1(d)\,C^6(1+\log C)^7+K_2(d,\Pxi),
  \]
  with explicit constants $K_1(d)$ \textup{(}depending only on $d$\textup{)} and $K_2(d,\Pxi)$ \textup{(}independent of $b$\textup{)}. Consequently, Theorems~\ref{thm:complexity}(2) and~\ref{thm:runs}(2) hold.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Put $\bx=(y,x)$, a primitive vector. If $y<(2\Pxi)^{\nu+1}$, then since $C_{\mathrm{sub}}(2,d+2,d!,\nu+1)\ge2^{(\nu+2)^6}>\nu+1$ and $6(d!)^2\log(d\cdot d!\,\Pxi)>\log(2\Pxi)$, we have $\log y<(\nu+1)\log(2\Pxi)$, which is less than the right side of~\eqref{eq:ridout2}. Let $y\ge(2\Pxi)^{\nu+1}$. We apply Lemma~\ref{lem:transfer} with $m=2$, the forms $L_1(\bx)=x_1$ and $L_2(\bx)=\xi x_1-x_2$, and $L_{\ell,1}(\bx)=x_1$, $L_{\ell,2}(\bx)=x_2$ for $\ell\in S$. Both systems are linearly independent; the distinct forms are $x_1$, $x_2$ and the $d$ conjugates of $L_2$, so $R\le d+2$; and $H_0=h(1,\xi)\le\frac1d\log\Pxi$ by Lemma~\ref{lem:algebraic}(1). The product in~\eqref{eq:transfer-product} is
\[
  y\,|\xi y-x|\prod_{\ell\in S}|y|_\ell\,|x|_\ell=y^2\Bigl|\xi-\frac xy\Bigr|\prod_{\ell\in S}|x|_\ell\,|y|_\ell\le y^{-1/(\nu+1)}.
\]
As $|x|\le(|\xi|+1)y\le2\Pxi\,y\le y^{(\nu+2)/(\nu+1)}$ and $y<y^{(\nu+2)/(\nu+1)}$, we have $\|\bx\|_\infty\le y^{(\nu+2)/(\nu+1)}$, so $y^{-1/(\nu+1)}\le\|\bx\|_\infty^{-1/(\nu+2)}$: this is~\eqref{eq:transfer-product} with $\nu+1$ in place of $\nu$. If~\eqref{eq:transfer-height} fails, with $\nu+1$ in place of $\nu$, $d+2$ in place of $R$ and $d!$ in place of $d_E$, then $\log y\le\log\|\bx\|_\infty$ gives~\eqref{eq:ridout2}. Otherwise Lemma~\ref{lem:transfer} gives a nonzero $\bz\in\Z^2$ with $z_1y+z_2x=0$ and $\|\bz\|_\infty\le d!\exp\bigl(144\,d!\,(1+\frac1d\log\Pxi)\bigr)$. Then $z_2\ne0$, since otherwise $z_1y=0$ and $\bz=0$; and $y$ divides $z_2$, as $\gcd(x,y)=1$. So $\log y\le\log d!+144\,d!\,(1+\frac1d\log\Pxi)$, which is again less than the right side of~\eqref{eq:ridout2}, since $C_{\mathrm{sub}}(2,d+2,d!,\nu+1)\ge2^{(d!+1)^7}>145\,d!$.

(2) In Case~1 of the proof of Theorem~\ref{thm:stammer}, Theorem~\ref{thm:ridout} is applied, with $\nu=\nu_\eta$ and $S$ the set of primes dividing $b$, to $B_1/q$, which is in lowest terms and satisfies $|\xi-B_1/q|\le b^{-(r+s+t)}\le1$. In the proof of Theorem~\ref{thm:runs}(1) it is applied to $B_1/q$ with $|\xi-B_1/q|\le b^{-(n+\lambda)}\le1$. In both places the hypothesis of~(1) holds whenever Theorem~\ref{thm:ridout} is used, so~(1) bounds $\log q$ by the right side of~\eqref{eq:ridout2}, which is at most the replacing quantity, as $\sum_{\ell\mid b}\log\ell\le\log b$. The rest of both proofs is unchanged; in Section~\ref{sec:runs} the resulting inequality $(n+\lambda)\log b\le\Nrun^{\mathrm{sub}}\log b$ still contradicts $n\ge\Nrun^{\mathrm{sub}}$, as $\lambda\ge2$.

(3) Every term in~\eqref{eq:Scrit}, \eqref{eq:Nsub}, and the replaced~\eqref{eq:Nrid} and~\eqref{eq:Nrun} is either constant in $b$ (since $\frac d{\log b}\cdot d!\log b=d\cdot d!$) or a positive $b$-free quantity divided by $\log b\ge\log2$ (and taking maxima and ceilings preserves non-increase). Hence $\Ncomp^{\mathrm{sub}}(d,\Pxi,b,C)$ and $\Nrun^{\mathrm{sub}}(d,\Pxi,b,\nu)$ are non-increasing in $b\ge2$, attaining their maxima at $b=2$. Put
\[
  F^\ast=d\Bigl(d!+\frac{1+\tfrac1d\log\Pxi+6(d!)^2\log(d\cdot d!\,\Pxi)}{\log2}\Bigr),\qquad G^\ast=\frac{d\log(2d\Pxi)}{\log2},
\]
and $S_{\mathrm{crit}}^\ast=S_{\mathrm{crit}}(d,\Pxi,2)$. For every $C\ge1$ and $b\ge2$, with $\eta=1/C$ and $\nu_\eta=\lceil2C\rceil$, we have $C_{\mathrm{sub}}(3,d+3,d!,\nu_\eta)>C_{\mathrm{sub}}(2,d+2,d!,\nu_\eta+1)$ (since $(16(d+7))^3\ge 144^3>2^{13}$, while $\nu_\eta+2\le 2(\nu_\eta+1)$ and the $\log_2$ factor at most doubles) and $C<C_{\mathrm{sub}}(3,d+3,d!,\nu_\eta)$, so
\[
  \Ncomp^{\mathrm{sub}}(d,\Pxi,b,C)\le\bigl(F^\ast+2dS_{\mathrm{crit}}^\ast+G^\ast+1\bigr)\,C_{\mathrm{sub}}(3,d+3,d!,\nu_\eta).
\]
Since $\nu_\eta+1\le4C$ and $\lfloor\log_2((d!+1)(\nu_\eta+1))\rfloor+1\le(\log_2(4(d!+1))+1)(1+\log C)$ for $C\ge1$, taking natural logarithms yields $\log\Ncomp^{\mathrm{sub}}(d,\Pxi,b,C)\le K_1(d)\,C^6(1+\log C)^7+K_2(d,\Pxi)$, where
\[
  K_1(d)=(\log2)\,4^6\,(16(d+7))^{79}(d!+1)^7\bigl(\log_2(4(d!+1))+1\bigr)^7>1
\]
depends only on $d$, and $K_2(d,\Pxi)=\log(F^\ast+2dS_{\mathrm{crit}}^\ast+G^\ast+1)$ is independent of $b$. Set $c(d)=(2K_1(d))^{-1/6}\in(0,1)$ and $C(n)=c(d)\,(\log n)^{1/6}/(\log\log n)^{7/6}$. Choose an explicit threshold $N_0(d,\Pxi)\ge e^{e^7}$ so that $C(n)\ge1$ (possible since $(\log n)^{1/6}/(\log\log n)^{7/6}$ increases for $n\ge e^{e^7}$) and $K_2(d,\Pxi)\le\frac12\log n$ for all $n\ge N_0(d,\Pxi)$. Then $1+\log C(n)<1+\frac16\log\log n<\log\log n$, so
\[
  \log\Ncomp^{\mathrm{sub}}\bigl(d,\Pxi,b,C(n)\bigr)\le K_1(d)\,c(d)^6\log n+K_2(d,\Pxi)\le\tfrac12\log n+\tfrac12\log n=\log n
\]
for every $n\ge N_0(d,\Pxi)$ and every $b\ge2$. Thus $\Ncomp^{\mathrm{sub}}(d,\Pxi,b,C(n))\le n$, and part~(2) together with Theorem~\ref{thm:complexity}(1) yields $p(n,\xi,b)>C(n)\,n$, proving Theorem~\ref{thm:complexity}(2).

For runs, define the $b$-independent constant $A_2=F^\ast+\log\bigl(d(2\Pxi)^d\bigr)/\log2>1$. Since $C_{\mathrm{sub}}\ge1$, $\Nrun^{\mathrm{sub}}(d,\Pxi,b,\nu)\le A_2\,C_{\mathrm{sub}}(2,d+2,d!,\nu+1)+1$ for every $b\ge2$. For $n\ge2A_2C_{\mathrm{sub}}(2,d+2,d!,1)$ let $\nu\ge0$ be the largest integer with $C_{\mathrm{sub}}(2,d+2,d!,\nu+1)\le n/(2A_2)$. Then $\Nrun^{\mathrm{sub}}\le n/2+1\le n$, so by~(2) a run of equal digits starting at position $n+1$ has length at most $(n+1)/(\nu+1)+2$. Since $2A_2>1$ and $\log_2C_{\mathrm{sub}}(2,d+2,d!,\nu+1)\ge(\nu+2)^6$, we have $\nu+2\le(\log_2n)^{1/6}$; and by the maximality of $\nu$, $\log(n/(2A_2))<\log C_{\mathrm{sub}}(2,d+2,d!,\nu+2)\ll_d(\nu+2)^6\bigl(1+\log(\nu+2)\bigr)^7$ (using $\nu+3\le\frac32(\nu+2)$). Since $\nu+2\le(\log_2 n)^{1/6}$ gives $1+\log(\nu+2)\ll\log\log n$ and $\log(n/(2A_2))\ge\frac12\log n$ for $n\ge(2A_2)^2$, for large $n$ this yields $\nu+1\gg_d(\log n)^{1/6}/(\log\log n)^{7/6}$, and so the run length is $\ll_d n(\log\log n)^{7/6}/(\log n)^{1/6}$. Every step is explicit and independent of $b$, so any $A=A(d,\Pxi)\ge e^{e^7}$ that is at least the threshold and larger than the implied constant gives Theorem~\ref{thm:runs}(2).
\end{proof}

The note~\cite[\S10]{FortyOne2026} remarks that Ridout's theorem is close to a special case of the subspace statement of~\cite{Alpoge2026}, although the constant stated for it is a tower of height~$3$ while that of the subspace statement is a single exponential. With the bounds of Proposition~\ref{prop:ridout2}(2), Theorems~\ref{thm:stammer}--\ref{thm:runs} rest, like Theorem~\ref{thm:cf}, on Theorem~\ref{thm:subspace} alone.

\section{Discussion}\label{sec:discussion}

\emph{Dependence on the announced theorems.} Theorems~\ref{thm:stammer} and~\ref{thm:complexity}(1) use Theorems~\ref{thm:subspace} and~\ref{thm:ridout}; Theorem~\ref{thm:runs}(1) uses only Theorem~\ref{thm:ridout}, and Theorems~\ref{thm:complexity}(2), \ref{thm:runs}(2) and~\ref{thm:cf} use only Theorem~\ref{thm:subspace}. Beyond these (and the effective Roth Theorem in Remark~\ref{rem:roth}), we use only classical facts about heights and continued fractions. Our arguments use that the thresholds of both theorems are linear in the logarithmic data ($1+H(L)+\log|D_K|+Q_T$, respectively $1+\log\|f\|_1+\sum_{\ell\in S}\log\ell$), and that the bound for $h(\by)$ in Theorem~\ref{thm:subspace} does not depend on $\nu$, $T$, $d_K$ or $D_K$. These two structural features suffice for the effective bounds of Theorems~\ref{thm:stammer}, \ref{thm:complexity}(1), \ref{thm:runs}(1) and~\ref{thm:cf}; the explicit quantitative rates of Theorems~\ref{thm:complexity}(2) and~\ref{thm:runs}(2) additionally use the stated dependence of $C_{\mathrm{sub}}$ on $\nu$.

\emph{Dependence on $b$.} Bugeaud's bounds~\cite[p.~231]{Bugeaud2008} do not depend on $b$. Our explicit formulas in Sections~\ref{sec:base}--\ref{sec:runs} involve $b$ and tighten as $b$ grows, but each of $\Nstam$, $\Ncomp$ and $\Nrun$ (as well as their Proposition~\ref{prop:ridout2} counterparts) is non-increasing in $b\ge2$: every term in~\eqref{eq:Scrit}, \eqref{eq:Nsub}, \eqref{eq:Nrid} and~\eqref{eq:Nrun} is either constant in $b$ or a positive $b$-free quantity divided by $\log b\ge\log2$, and taking maxima and ceilings preserves non-increase. Hence the single $b$-free values at $b=2$ apply simultaneously to every base $b\ge2$, matching the $b$-independence of~\cite[p.~231]{Bugeaud2008} (and yielding the base-uniform bounds of Theorems~\ref{thm:complexity}(2) and~\ref{thm:runs}(2)).

\emph{Continued fractions and sharper bounds.} Bugeaud~\cite[Theorem~1.1]{Bugeaud2013} proved, ineffectively, that the sequence of partial quotients $\mathbf a=a_1a_2\cdots$ of a real algebraic number of degree at least~$3$ satisfies $p(n,\mathbf a)/n\to\infty$, and he wrote that it ``seems to be possible to prove'' a lower bound $p(n,\mathbf a)\ge(1+1/M')n$, with $M'$ effectively computable, by the methods of~\cite{Bugeaud2008,BugeaudEvertse2008} (see~\cite[\S6]{Bugeaud2013}). If the partial quotients are unbounded, then $p(1,\mathbf a)=+\infty$ and $p(n,\mathbf a)>Cn$ holds trivially; when they are bounded by $\bar a$, the proof of Theorem~\ref{thm:complexity} does not carry over: on the Diophantine side there are no $p$-adic places to cancel $q_r^2$ in the four-variable system of Theorem~\ref{thm:cf}(3) when $r\approx Ct$, and on the combinatorial side bounded-alphabet words of linear complexity can avoid large repetitions altogether.

\begin{question}\label{q:open}
\begin{enumerate}
  \item Let $\xi$ be a real algebraic number of degree $d\ge3$ whose partial quotients $\mathbf a=a_1a_2\cdots$ are bounded by $\bar a$. Is there, for every $C\ge1$, an explicitly computable $N$ \textup{(}allowed to depend on $d$, $\Pxi$, $\bar a$ and $C$\textup{)} such that $p(n,\mathbf a)>Cn$ for every $n\ge N$?
  \item Is there an effective Subspace Theorem whose threshold constant depends polynomially on $\nu+1$ \textup{(}with $h(\by)$ independent of $\nu$; compare~\cite[Question~8.1(1)]{GoelNormForms2026}\textup{)}? By the proof of Proposition~\ref{prop:ridout2}(3), any such theorem would yield a threshold $\Ncomp(C)$ polynomial in $C$ and hence an explicit complexity lower bound $p(n,\xi,b)\gg n^{1+\delta}$ for every sufficiently large $n$.
\end{enumerate}
\end{question}
It is not known whether the partial quotients of a real algebraic number of degree at least~$3$ can be bounded; they are conjectured to be unbounded~\cite[\S1]{AdamczewskiBugeaud2005}.

\section*{Acknowledgments}
We thank Yin-Kai Yu for correspondence.

This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\appendix

\section{The statements used from~\texorpdfstring{\cite{Alpoge2026}}{Alp\"oge and collaborator}}\label{app:lean}

Theorems~\ref{thm:subspace} and~\ref{thm:ridout} and the statement in Remark~\ref{rem:roth} transcribe the Lean statements below, from the files \texttt{EffectiveSubspace.lean}, \texttt{EffectiveRidout.lean} and \texttt{EffectiveRoth.lean} in the archive \texttt{statements\_only.tar.gz} of~\cite{Alpoge2026}. We quote the version of 7 December 2026, with long lines wrapped for printing (blank lines omitted). The archive and the files have the following hashes:
{\footnotesize\[
\begin{array}{ll}
\text{SHA-256 of the archive:} & \texttt{8320c39d8c43ba74d4ba5d3b2e3bb87a6340764d1c2e5d923d3f99f848636796},\\
\text{MD5, \texttt{EffectiveSubspace.lean}:} & \texttt{c6152b8b814de95b15fed3e0cd50373b},\\
\text{MD5, \texttt{EffectiveRidout.lean}:} & \texttt{da8c562995bd3add75eca8d194a55b71},\\
\text{MD5, \texttt{EffectiveRoth.lean}:} & \texttt{1997cc5fd366dd394498bdc73a9d759b}.
\end{array}
\]}

\emph{Subspace.} In the first file, as shown by the definitions below, \texttt{affineHeight x} is the projective height $h(\bx)=\frac1{d_K}\log H_K(\bx)$ of Section~\ref{sec:prelim} (no coordinate $1$ is prepended), while \texttt{formHeight l} prepends $1$ and is $h(1,\mathbf l)$. Likewise \texttt{listHeight L} is $H(L)$, \texttt{leftHandSide} is $\Pi(\bx)$, \texttt{Frames} states that the chosen forms are linearly independent at each infinite place and at each place of $T$, and \texttt{singleBound} is $C_{\mathrm{sub}}$. The infinite places carry the exponent \texttt{w.mult}, which is our $\varepsilon_w$. In \texttt{exists\_hyperplane\_of\_singleBound} the variable \texttt{r} is our dimension $m$ and the parameter \texttt{n} is our $\nu$; \texttt{n} enters \texttt{singleBound} as its last argument, which that definition calls \texttt{t} (its first argument, called \texttt{n} there, is our $m$).
\begin{Verbatim}[fontsize=\scriptsize,breaklines=true,breakanywhere=true]
def infiniteNorm (w : InfinitePlace K) (x : Fin n → K) : ℝ := ⨆ i : Fin n, w (x i)
def finiteNorm (v : FinitePlace K) (x : Fin n → K) : ℝ := ⨆ i : Fin n, v (x i)
def relativeLogHeight (x : Fin n → K) : ℝ :=
  (∏ w : InfinitePlace K, infiniteNorm w x ^ w.mult) * ∏ᶠ v : FinitePlace K, finiteNorm v x
def affineHeight (x : Fin n → K) : ℝ := Real.log (relativeLogHeight x) / (Module.finrank ℚ K : ℝ)
def formHeight (l : Fin n → K) : ℝ := affineHeight (Fin.cons 1 l : Fin (n + 1) → K)
def listHeight {R : ℕ} (L : Fin R → Fin n → K) : ℝ := ⨆ r : Fin R, formHeight (L r)
def leftHandSide {R : ℕ} (L : Fin R → Fin n → K) (T : Finset (FinitePlace K))
    (fI : InfinitePlace K → Fin n → Fin R) (fF : FinitePlace K → Fin n → Fin R) (x : Fin n → K) : ℝ :=
  (∏ w : InfinitePlace K, ∏ i : Fin n, (w (L (fI w i) ⬝ᵥ x) / infiniteNorm w x) ^ w.mult) *
    ∏ v ∈ T, ∏ i : Fin n, v (L (fF v i) ⬝ᵥ x) / finiteNorm v x
def Frames {R : ℕ} (L : Fin R → Fin n → K) (T : Finset (FinitePlace K))
    (fI : InfinitePlace K → Fin n → Fin R) (fF : FinitePlace K → Fin n → Fin R) : Prop :=
  (∀ w, LinearIndependent K fun i => L (fI w i)) ∧ ∀ v ∈ T, LinearIndependent K fun i => L (fF v i)
def singleBound (n R d t : ℕ) : ℕ :=
  2 ^ ((16 * (n + R + 1)) ^ (3 * n + 70)
    * ((d + 1) ^ 7 * (t + 1) ^ 6 * (Nat.log 2 ((d + 1) * (t + 1)) + 1) ^ 7))
def exists_hyperplane_of_singleBound : Prop := ∀ (r R n : ℕ) (K : Type) [Field K] [NumberField K]
    (L : Fin R → Fin r → K) (T : Finset (FinitePlace K)) (fI : InfinitePlace K → Fin r → Fin R)
    (fF : FinitePlace K → Fin r → Fin R) (hr : 2 ≤ r) (hF : Frames L T fI fF) (x : Fin r → K)
    (hx : x ≠ 0)
    (hle : leftHandSide L T fI fF x ≤ Real.exp (-(r + 1 / ((n : ℝ) + 1)) * finrank ℚ K * affineHeight x))
    (hlt : singleBound r R (finrank ℚ K) n * (1 + listHeight L + Real.log |(discr K : ℝ)| +
        ∑ v ∈ T, Real.log (Ideal.absNorm v.maximalIdeal.asIdeal)) < affineHeight x),
    ∃ y : Fin r → K, y ≠ 0 ∧ y ⬝ᵥ x = 0 ∧ affineHeight y ≤ 4 ^ r * (r + 1) ^ 2 * (1 + listHeight L)
\end{Verbatim}

\emph{Ridout.} In the second file, \texttt{coefficientNorm f} is $\|f\|_1$, \texttt{logSum S} is $\sum_{\ell\in S}\log\ell$, and \texttt{padicNorm l} is $|\cdot|_\ell$. The statement is \texttt{ridoutWith\_explicit}, that is, \texttt{RidoutWith ridoutExplicit}: for all $d\ge2$ and $t$, \texttt{RidoutBound} holds with $\varepsilon=1/(t+1)$ and $C=$ \texttt{ridoutExplicit d t}. Here \texttt{t} is our $\nu$, and, as \texttt{\^{}} associates to the right, \texttt{ridoutExplicit d t} is $C_{\mathrm{Rid}}(d,\nu)$.
\begin{Verbatim}[fontsize=\scriptsize,breaklines=true,breakanywhere=true]
def coefficientNorm (f : Polynomial ℤ) : ℝ := ∑ i ∈ f.support, |(f.coeff i : ℝ)|
def logSum (S : Finset ℕ) : ℝ := ∑ l ∈ S, Real.log l
def RidoutBound (d : ℕ) (ε C : ℝ) : Prop :=
  ∀ f : Polynomial ℤ, f.natDegree = d → Irreducible (f.map (Int.castRingHom ℚ)) →
    ∀ α : ℝ, Polynomial.aeval α f = 0 → ∀ S : Finset ℕ, (∀ l ∈ S, l.Prime) →
      ∀ x y : ℤ, x ≠ 0 → 0 < y → IsCoprime x y →
        C * (1 + Real.log (coefficientNorm f) + logSum S) ≤ Real.log y →
        (y : ℝ) ^ (-2 - ε) < |α - x / y| *
          ∏ l ∈ S, ((padicNorm l (x : ℚ) * padicNorm l (y : ℚ) : ℚ) : ℝ)
def RidoutWith (C : ℕ → ℕ → ℕ) : Prop :=
  ∀ d t : ℕ, 2 ≤ d → RidoutBound d (1 / ((t : ℝ) + 1)) (C d t)
def ridoutExplicit (d t : ℕ) : ℕ :=
  2 ^ ((d + t + 2) ^ (2 * d + 4) ^ (24 * (t + 1) ^ 2 + 2) + 2) ^ 16000
def ridoutWith_explicit : Prop := RidoutWith ridoutExplicit
\end{Verbatim}

\emph{Roth.} In the third file, \texttt{n} is our $\nu$, \texttt{Nat.log 2} is $\lfloor\log_2\rfloor$, and \texttt{rothExplicitThreshold e n} is $C_{\mathrm{Roth}}(e,\nu)$.
\begin{Verbatim}[fontsize=\scriptsize,breaklines=true,breakanywhere=true]
def rothExplicitThreshold (e n : ℕ) : ℕ :=
  2 ^ (2 ^ 64 * (n + 1) ^ 6 * (Nat.log 2 (e * (n + 1)) + 2) ^ 5)
def rpow_lt_abs_sub_of_rothExplicitThreshold : Prop :=
  ∀ (n : ℕ) (f : Polynomial ℤ) (hf : 2 ≤ f.natDegree)
    (hirr : Irreducible (f.map (Int.castRingHom ℚ))) (α : ℝ) (hα : Polynomial.aeval α f = 0)
    (x y : ℤ) (hy : 0 < y)
    (hC : rothExplicitThreshold f.natDegree n *
      (1 + Real.log (∑ i ∈ f.support, |(f.coeff i : ℝ)|)) ≤ Real.log y),
    (y : ℝ) ^ (-2 - 1 / ((n : ℝ) + 1)) < |α - x / y|
\end{Verbatim}

\end{document}